\documentclass[12pt]{article}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Schwinger--Strebel measures for planar four-point correlators},pdfauthor={Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist[enumerate]{itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[1]
\title{Schwinger--Strebel measures\\for planar four-point correlators}
\author{Zhenyu Sun}
\date{November 17, 2026}
\begin{document}
\maketitle

\begin{abstract}
The inverse-Schwinger construction associates finite positive measures on
decorated moduli space to connected planar correlators of a free Hermitian
matrix scalar.  We determine their Lebesgue decomposition after integrating
the perimeter variables in the four-point case.  The reduced normal-ordered
skeletons comprise ten multigraph types and $115$ oriented cells with fixed
vertex labels.  The path and four-cycle types have projection rank one;
all other types have rank two almost everywhere.  For a nonzero correlator,
a singular component exists precisely when the operator degrees admit a
two-against-two balance.  The only purely singular degree multisets are
$\{1,1,2,2\}$ and $\{2,2,2,2\}$.  At equal degree $k\geq2$, exact mass
formulas give the sharp lower bound $3/(k+1)$ for the singular fraction,
a quantitative stability estimate, and fixed-ratio and near-symmetric
large-degree limits.  We derive square and path marginal densities,
including a uniform inverse-cross-ratio law at unit square shapes and a
common rate, and the exact path endpoint exponents.  The square density is
finite and jointly smooth for all positive shapes and rates.  For maximal
$n$-point cells, a nondegenerate period system on the canonical cover of
genus $n-3$ proves that the projections are submersions everywhere and
yields a perimeter-simplex density formula.  Admissible gamma-shape
contractions converge weakly and admit a compensated first variation
under a local H\"older condition on test-function pullbacks.
\end{abstract}

\tableofcontents

\section{Introduction and main results}
\label{sec:introduction}

The Schwinger--Strebel construction sends a planar free-field diagram to a
metric ribbon graph and hence to a punctured Riemann surface with positive
perimeters.  Even when the original Schwinger density is smooth and
strictly positive, its image on undecorated moduli space can have different
dimensions.  Determining which diagrams retain singular support after
perimeter integration is therefore a concrete question about the
projection of Strebel cells.  The answer is sensitive to ribbon topology:
two cells with the same dimension and zero orders can have different
projection ranks.

We study the normal-ordered single-trace operators
\[
 \mathcal O_J(x)=(JN^J)^{-1/2}:\!\operatorname{tr}\phi^J(x)\!:
\]
of a free Hermitian $U(N)$ matrix scalar in four-dimensional Euclidean
space, with propagator $(4\pi^2|x-y|^2)^{-1}$.  All insertion points are
pairwise distinct, all degrees are positive integers, and the connected
planar coefficient is extracted with the factor $N^{n-2}$.
The Strebel critical graph is the ribbon \emph{dual} of the reduced
field-theory skeleton.  This duality determines the perimeter constraints,
zero orders, and dimension counts used below.

For four labelled punctures we identify
\[
 \mathcal M_{0,4}=\mathbb C\setminus\{0,1\},
 \qquad (z_1,z_2,z_3,z_4)=(0,1,\eta,\infty),
\]
and write $\nu_{\mathbf J}$ for the finite positive measure obtained by
integrating all perimeters.  Its total mass is exactly the connected
planar field-theory correlator.  The main conclusions are as follows.

\begin{enumerate}
\item \textbf{Complete rank classification.}
There are ten reduced multigraph types and $115$ oriented ribbon cells
with the four vertex labels fixed.  Of these, twelve path cells and three
four-cycle cells project with rank one onto real cross-ratio intervals.
The other one hundred cells have rank two almost everywhere and give
absolutely continuous measures on $\mathcal M_{0,4}$
(Theorems~\ref{thm:comb-four-point-classification} and
\ref{thm:four-point-projection-rank}).  We also classify the exact
preimage of the real cross-ratio locus using orientation-reversing
metric ribbon automorphisms (Proposition~\ref{prop:four-point-real-locus}).

\item \textbf{A degree criterion for the Lebesgue decomposition.}
For a nonzero connected planar correlator, the singular component is
nonzero if and only if $J_a+J_c=J_b+J_d$ for some permutation of the four
labels.  Pure singularity occurs exactly for the degree multisets
$\{1,1,2,2\}$ and $\{2,2,2,2\}$.  Every resulting measure is atomless
(Theorem~\ref{thm:charge-lebesgue-classification}).

\item \textbf{Exact singular mass, stability, and large-degree limits.}
The singular mass for arbitrary degrees is a sum over twelve paths and
three cycles, with the cycle sums evaluated by finite geometric series.
For equal degree $k\geq2$, write
$A=\Delta_{12}\Delta_{34}$,
$B=\Delta_{13}\Delta_{24}$, and
$C=\Delta_{14}\Delta_{23}$.  Then
\[
 \frac{\nu_{kkkk}^{\mathrm s}(\mathcal M_{0,4})}
 {G^{(0)}_{kkkk}}\geq\frac{3}{k+1}.
\]
For $k\geq3$, equality holds exactly when $A=B=C$, a condition realized
by four equidistant Euclidean insertion points.  At those points the
singular fraction is $3/(k+1)$ and the absolutely continuous fraction is
$(k-2)/(k+1)$ (Theorem~\ref{thm:equal-charge-bound}).  A global remainder
in squared logarithmic channel ratios controls near equality and has
the exact quadratic coefficient at the symmetric configuration
(Theorem~\ref{thm:equal-charge-stability}).  At fixed positive $A,B,C$,
with $A=\max(A,B,C)$, the singular fraction satisfies
\[
 \lim_{k\to\infty}
 \frac{\nu_{kkkk}^{\mathrm s}(\mathcal M_{0,4})}{G^{(0)}_{kkkk}}
 =1-\frac{2BC}{A(B+C)}.
\]
This limit is positive unless $A=B=C$.  A simultaneous scaling of the
channel ratios as $e^{u_i/k}$ gives a uniform transition formula
(Theorem~\ref{thm:equal-charge-large-degree} and
Proposition~\ref{prop:equal-charge-transition}).

\item \textbf{Explicit marginal measures.}
We integrate the scale and perimeter constraints for the square and path
cells.  The square marginal is finite and jointly smooth in the interior
for all positive shapes and rates, with explicit tail bounds for shapes
at least one.  Unit shapes and a common rate give
$\eta^{-1}\sim\operatorname{Uniform}(0,1)$ on a square cell.
For the complete equal-distance $2222$ correlator this produces the
anharmonic-invariant measure
\[
 4\Delta_0^4\delta(\Im\eta)
 \max\{1,|\Re\eta|,|1-\Re\eta|\}^{-2}\,d^2\eta.
\]
The path marginal has a closed expression at unit shapes and explicit
endpoint asymptotics for every positive shape
(Section~\ref{sec:sa-four-point}).

\item \textbf{Maximal-cell geometry and controlled contractions.}
For every $n\geq4$, an explicit real period Jacobian on the canonical
cover of genus $n-3$ proves that maximal-cell projections have rank
$2n-6$ everywhere.  After integrating the scale, their densities have
an exact integral representation over $n-1$ normalized perimeter
variables (Section~\ref{sec:sa-period-system}).  Admissible gamma-shape
contractions converge weakly, and locally H\"older pullbacks have a
compensated first variation.  When the four-point limit changes from
an area measure to a path or cycle measure, its total variation distance
from every approximating probability measure remains one
(Section~\ref{sec:gamma-contraction}).
\end{enumerate}

The path and cycle formulas determine the mass carried by the real
cross-ratio locus.  The remaining cells contribute area measures, whose
maximal-cell densities can be expressed in period coordinates.  Mirror
cells contribute conjugate measures and are both retained, including
when their total masses agree.

\subsection{Relation to earlier work}

The Schwinger--Strebel construction gives a geometric organization of free
large-$N$ matrix correlators.  Gopakumar reorganized Schwinger-parametrized
correlators into skeleton graphs and moduli-space integrals
\cite{GopakumarII}, and identified inverse Schwinger parameters with the
metric lengths of the dual Strebel critical graph \cite{GopakumarIII}.
The underlying correspondence between metric ribbon graphs and decorated
Riemann surfaces is furnished by Strebel's theorem \cite{Strebel}; its
relation to matrix integrals and intersection theory was developed by
Kontsevich \cite{Kontsevich}.  We use this established dictionary to study
the measures obtained after forgetting the perimeter variables.
Cellwise regularity is justified using homological coordinates for
meromorphic quadratic differentials and the real-period description of
the Strebel locus \cite{BertolaKorotkin}.

Explicit four-point calculations already reveal both extended and
localized support.  Aharony, Komargodski, and Razamat computed several
families of Strebel differentials, analyzed their worldsheet operator
product expansions, and exhibited correlators supported on proper
subsets of moduli space \cite{AharonyKomargodskiRazamat}.  David and
Gopakumar obtained an explicit worldsheet four-point function in the
$Y$-diagram family and expressed the general four-point problem in elliptic coordinates
\cite{DavidGopakumar}.  The distributional interpretation of localized
correlators and explicit square and whale differentials were developed
further in \cite{AharonyDavidGopakumarKomargodskiRazamat}.  Large-charge
localization for extremal correlators, including the lollipop family,
was studied in \cite{DavidGopakumarMukhopadhyay}.  An independent
combinatorial approach expresses general multi-trace correlators through
permutations and reduced graphs at arbitrary genus \cite{Suzuki}.
These results provide benchmarks for the present calculations.  In
particular, the existence of the Schwinger--Strebel pushforward,
distributional support, and explicit $Y$-diagram solutions are established
parts of the construction.

The present results determine the Lebesgue decomposition for every
nonzero connected planar four-point correlator at fixed operator degrees.
The graph classification and projection-rank analysis identify all
singular sectors, and their finite-charge weights give the singular mass
without solving a period problem.  At equal degrees, these weights also
give the sharp mass bound, its stability estimate, and the two large-degree
limits.  For the square family, we integrate the known local differential
formula over all perimeters and analyze the resulting marginal for
arbitrary positive shapes.  For maximal cells, we make the real-period
characterization explicit through a nonzero Jacobian determinant and a
scale-integrated density formula.

The detailed positive-integer multiplicity solutions appear in
Appendix~\ref{subsec:comb-charge-conditions}; independent finite
enumeration and numerical checks are described in
Appendix~\ref{sec:verification}.

\section{The connected planar Wick expansion}
\label{sec:wick}

Let $x_{ij}=x_i-x_j$ and
$\Delta_{ij}=(4\pi^2|x_{ij}|^2)^{-1}$.  We use the action and propagator
\begin{equation}
 S_0=\frac12\int_{\mathbb R^4}
      \operatorname{tr}(\partial_\mu\phi\,\partial^\mu\phi)\,d^4x,
 \qquad
 \langle\phi^a{}_b(x_i)\phi^c{}_d(x_j)\rangle
       =\delta^a{}_d\delta^c{}_b\Delta_{ij}.
 \label{eq:field-propagator}
\end{equation}
The normalized planar coefficient is
\begin{equation}
 G^{(0)}_{\mathbf J}(x)
 =\lim_{N\to\infty}N^{n-2}
   \left\langle\prod_{i=1}^n\mathcal O_{J_i}(x_i)\right\rangle_{\rm conn}.
 \label{eq:planar-correlator}
\end{equation}
Normal ordering excludes contractions within an individual trace.
The chosen normalization gives
$\lim_{N\to\infty}\langle\mathcal O_J(x)\mathcal O_K(y)\rangle
=\delta_{JK}\Delta(x-y)^J$: the planar two-vertex pairings reverse
the cyclic order and admit $J$ cyclic shifts.

Put $2M=\sum_iJ_i$.  If this sum is odd, the correlator is zero.
Otherwise let $\mathcal H$ be a set of $2M$ trace slots and let
$\alpha$ be the permutation whose $n$ cycles record the fixed cyclic
orders on the traces.  Let $\iota(h)$ be the insertion label containing
slot $h$.  A Wick pairing is a fixed-point-free involution $\beta$.
It is normal-ordered when $\iota(h)\ne\iota(\beta h)$ for every $h$,
and connected exactly when $\langle\alpha,\beta\rangle$ acts
transitively on $\mathcal H$.  On such a connected pairing the genus is
defined by
\begin{equation}
 2-2g=n-M+c(\alpha\beta),
 \label{eq:wick-genus}
\end{equation}
where $c$ denotes the number of permutation cycles.  Let
$\mathcal P^{(0)}_{\mathbf J}$ be the set satisfying all three conditions:
normal ordering, transitivity, and genus zero.

\begin{proposition}[Exact connected planar coefficient]
\label{prop:wick-coefficient}
For positive integer degrees and pairwise distinct insertion points,
\begin{equation}
 G^{(0)}_{\mathbf J}(x)
 =\frac1{\sqrt{\prod_iJ_i}}
   \sum_{\beta\in\mathcal P^{(0)}_{\mathbf J}}
   \prod_{\{h,\beta h\}}
          \Delta_{\iota(h),\iota(\beta h)},
 \label{eq:wick-coefficient}
\end{equation}
where the product takes each unordered pair once.
\end{proposition}

\begin{proof}
The double-line contraction produces one colour loop for every cycle of
$\alpha\beta$, so its colour factor is $N^{c(\alpha\beta)}$.
External normalization contributes
$N^{-M}/\sqrt{\prod_iJ_i}$, and the prefactor in
\eqref{eq:planar-correlator} leaves $N^{-2g}$ by
\eqref{eq:wick-genus}.  Connected cumulants select precisely the
transitive contraction graphs.  Normal ordering excludes the indicated
self-pairings.  Taking the planar limit gives the formula.
\end{proof}

The inverse-Schwinger representation and its bundle convolution are
\begin{align}
 \Delta_{ij}
 &=\frac1{16\pi^2}\int_0^\infty e^{-\ell |x_{ij}|^2/4}\,d\ell,
 \label{eq:inverse-schwinger}\\
 \int_{(0,\infty)^m}
 F(\ell_1+\cdots+\ell_m)\,d\ell_1\cdots d\ell_m
 &=\frac1{\Gamma(m)}\int_0^\infty
 F(\ell)\ell^{m-1}\,d\ell.
 \label{eq:bundle-convolution}
\end{align}
The second identity follows from the volume of the positive simplex;
it holds first for nonnegative measurable $F$ and then for integrable
$F$.  Its use requires a geometric definition of a bundle, supplied by
the reduction below.

\section{Reduced ribbon maps and exact Wick multiplicities}
\label{sec:comb-reduction}

All ribbon maps in this section are connected and oriented.  Their vertices
are individually labelled by $1,\ldots,n$, and an isomorphism preserves every
vertex label and every cyclic order.  We assume $n\geq3$.  A loop is an edge
whose two ends lie at the same vertex.  A face degree counts boundary darts,
so that a bridge, when present, occurs twice on the boundary of its incident
face.  The normal-ordering condition is precisely the exclusion of loops in
the original Wick map.

\begin{definition}
\label{def:comb-reduced}
A reduced skeleton is a loopless planar ribbon map in which every face has
degree at least three.  A multiplicity on a skeleton $G$ is a family
$m=(m_e)_{e\in E(G)}$ of positive integers.  The parallel expansion
$M(G,m)$ replaces the ribbon corresponding to $e$ by $m_e$ consecutive
parallel ribbons, with the induced cyclic orders at its ends.
\end{definition}

The skeleton $G$ and its dual $G^\vee$ have different roles.  The vertices of
$G$ are the field-theory insertions, whereas the faces of $G^\vee$ are the
labelled Strebel punctures.  In particular, the critical graph of the
Strebel differential is $G^\vee$, not $G$.  We use the edge bijection
$E(G)\simeq E(G^\vee)$ without changing edge names.

\begin{proposition}[Unique reduction]
\label{prop:comb-unique-reduction}
Every connected loopless planar ribbon map with at least three vertices
has a unique reduced skeleton and a unique positive multiplicity vector,
up to the preceding notion of isomorphism.  Equivalently, deleting empty
digons in any order produces the same skeleton and the same bundle
multiplicities.  Parallel expansion is inverse to this reduction.
\end{proposition}

\begin{proof}
Remove a small open disc about each vertex.  The ribbons become disjoint
properly embedded arcs in an oriented sphere with $n$ boundary components.
Their endpoints lie on distinct boundary components.  Two such arcs are
parallel when they are isotopic with endpoints allowed to move along
their assigned boundary components.  This is an equivalence relation
defined on the punctured surface, independently of the other arcs.

Disjoint arcs in one equivalence class cobound strips containing no other
boundary component.  Since $n\geq3$, the arcs in a class have a linear
order across a maximal such strip; the annular exceptional case in which
all arcs join the only two boundary components does not occur.  An arc
lying between consecutive members of the class would itself belong to
the same class.  Consequently consecutive members bound empty digons.
Conversely, the two sides of an empty digon are parallel.  Retaining one
representative of each class therefore removes precisely the empty
digons.  Distinct classes cannot merge during this operation, since their
isotopy classes were defined relative to all the fixed boundary components.
The multiplicity of the retained edge is the cardinality of its class.

The remaining map has no face of degree one, since it has no loop.  A
degree-two face would either be an empty digon or the doubled boundary of
the sole edge of a two-vertex graph.  Both alternatives are excluded.
Thus the resulting skeleton is reduced.  Inserting the prescribed number
of consecutive parallel arcs into each strip reverses the construction
uniquely and proves the assertion.
\end{proof}

\begin{proposition}[Automorphisms and labelled pairings]
\label{prop:comb-exact-weight}
Let $G$ be a reduced skeleton and let $m_e\geq1$.  Put
\begin{equation}
 J_i=\sum_{e\ni i}m_e,
 \qquad
 M=\sum_e m_e=\frac12\sum_iJ_i.
 \label{eq:comb-valences}
\end{equation}
The number of labelled Wick pairings whose reduced data are $(G,m)$ is
\begin{equation}
 N_{G,m}=\frac{\prod_iJ_i}{|\operatorname{Aut}(G,m)|}.
 \label{eq:comb-general-orbit-weight}
\end{equation}
For planar maps with the $n\geq3$ vertices individually labelled,
$\operatorname{Aut}(G,m)$ is trivial.  Hence the contribution of one
oriented skeleton and one multiplicity vector to the normalized planar
correlator is
\begin{equation}
 G^{(0)}_{G,m}(x)
 =\sqrt{\prod_iJ_i}\prod_{e=ij}\Delta_{ij}(x)^{m_e},
 \qquad
 \Delta_{ij}(x)=\frac{1}{4\pi^2x_{ij}^2}.
 \label{eq:comb-one-skeleton-weight}
\end{equation}
Its inverse-Schwinger measure is
\begin{equation}
 \frac{\sqrt{\prod_iJ_i}}{(16\pi^2)^M}
 \prod_{e=ij}
 \left[
   \frac{\sigma_e^{m_e-1}}{(m_e-1)!}
   e^{-\sigma_ex_{ij}^2/4}\,d\sigma_e
 \right].
 \label{eq:comb-schwinger-weight}
\end{equation}
\end{proposition}

\begin{proof}
Fix the trace permutation with cycles of lengths $J_1,\ldots,J_n$.
Independent cyclic changes of the starting slot act on Wick involutions
by conjugation.  The acting group has order $\prod_iJ_i$, and its orbits
are precisely the isomorphism classes of ribbon maps with individually
labelled vertices and the prescribed valences.  Its stabilizer is the
corresponding orientation-preserving map automorphism group.

Unique reduction induces an isomorphism
\begin{equation}
 \operatorname{Aut}(M(G,m))\simeq\operatorname{Aut}(G,m).
 \label{eq:comb-automorphism-isomorphism}
\end{equation}
Indeed, an automorphism induces one of the reduced map.  If it acts
trivially on the reduced map, consider any parallel bundle.  At least one
end of its skeleton edge has skeleton degree at least two, since $G$ is
connected and has at least three vertices.  The neighbouring skeleton
edges distinguish the ends of the linear order in that bundle, forcing
the automorphism to fix all of its ribbons.  Thus the kernel is trivial.
Conversely, a multiplicity-preserving skeleton automorphism lifts by
mapping the ribbons of each bundle in their induced order.  Orbit--stabilizer
now gives \eqref{eq:comb-general-orbit-weight}.

For completeness, triviality in the planar labelled case follows directly
from the metric ribbon-graph form of the Strebel correspondence.  Give
every edge of $G^\vee$ length one.  A ribbon automorphism of $G$ preserves
this metric and every face label of $G^\vee$.  It therefore extends, through
the canonical flat-cylinder construction, to a holomorphic automorphism
of the corresponding punctured Riemann sphere fixing all $n$ punctures.
A holomorphic automorphism of the sphere fixing three distinct points is
the identity.  Its restriction to the critical graph is the original
automorphism, which is therefore trivial.

Dividing the number $\prod_iJ_i$ by the external normalization
$\sqrt{\prod_iJ_i}$ gives \eqref{eq:comb-one-skeleton-weight}.
The convolution identity for $m_e$ positive inverse Schwinger parameters
then gives \eqref{eq:comb-schwinger-weight}.
\end{proof}

\begin{remark}
The triviality assertion uses the planar, individually labelled setting.
If vertex labels are quotiented or higher genus is considered, the
automorphism factor in \eqref{eq:comb-general-orbit-weight} must be retained.
For a fixed representative of an unlabelled skeleton, the equivalent
summation conventions are
\begin{equation}
 \sum_{[m]}\frac{F(m)}{|\operatorname{Aut}(G,m)|}
 =\frac{1}{|\operatorname{Aut}(G)|}\sum_mF(m),
 \label{eq:comb-multiplicity-orbits}
\end{equation}
where the left sum is over multiplicity orbits and the right sum is over
all assignments to the temporarily distinguished edges.  One must choose
one of these conventions, rather than apply both quotients.
\end{remark}

\begin{proposition}[Dimension and perimeter restrictions]
\label{prop:comb-dimension}
Let $G$ be a reduced planar skeleton with $n\geq3$ vertices, $E$ edges,
and face degrees $(d_f)_{f\in F(G)}$.  Then
\begin{equation}
 n-1\leq E\leq3n-6,
 \qquad
 3n-6-E=\sum_{f\in F(G)}(d_f-3).
 \label{eq:comb-defect}
\end{equation}
The corresponding Strebel differential has one zero of order $d_f-2$
for each face $f$ of $G$.  Its decorated cell has real dimension $E$.
In particular, the cell is top-dimensional exactly when every face of
$G$ is triangular, or equivalently when $G^\vee$ is trivalent.

Writing $B_G$ for the unsigned vertex--edge incidence matrix, the
perimeters and charges satisfy
\begin{equation}
 p=B_G\sigma,
 \qquad
 J=B_Gm.
 \label{eq:comb-incidence}
\end{equation}
For every positive edge-length vector,
\begin{equation}
 \sum_{j\ne i}p_j-p_i
 =2\sum_{e\not\ni i}\sigma_e\geq0.
 \label{eq:comb-polygon-perimeters}
\end{equation}
Equality holds if and only if every edge is incident to $i$.
\end{proposition}

\begin{proof}
Euler's identity gives $|F(G)|=E-n+2$, and counting face darts gives
$\sum_fd_f=2E$.  Subtracting three times Euler's expression proves
\eqref{eq:comb-defect}; connectedness gives the lower bound on $E$.
The statements about zeros and dimensions follow from duality and the
positive edge-length coordinates.  The incidence identities follow by
traversing the boundary of the face of $G^\vee$ corresponding to vertex $i$.
Each edge has two distinct endpoints, so summing the resulting perimeter
identities gives \eqref{eq:comb-polygon-perimeters}.
\end{proof}

\section{Complete classification of reduced four-point skeletons}
\label{sec:comb-four-point}

We classify the skeletons before imposing the external charges.
Throughout this section the four insertion labels are fixed.  Repeated
edge names such as $12_a,12_b$ denote distinct skeleton edges; their
non-homotopy is part of the ribbon embedding.  Edges in different homotopy classes remain distinct when their endpoints
agree.

The following edge lists choose representatives of the ten abstract
multigraph types:
\begin{align}
 S &: \{12,13,14\}, &
 P &: \{12,23,34\}, \nonumber\\
 C &: \{12,23,34,14\}, &
 T &: \{12,13,23,14\}, \nonumber\\
 D_s &: \{12_a,12_b,13,14\}, &
 D_o &: \{12_a,12_b,13,24\}, \nonumber\\
 H &: \{12,13,23,14,24\}, &
 L &: \{12_a,12_b,13,23,14\}, \nonumber\\
 K &: \{12,13,14,23,24,34\}, &
 M &: \{12_a,12_b,13,23,14,24\}.
 \label{eq:comb-type-edges}
\end{align}
Here $S$ is a star, $P$ is a path, $C$ is a four-cycle, $T$ is a triangle
with a pendant edge, and $H$ is $K_4$ with one edge removed.  In $D_s$ the
two pendant edges meet the same endpoint of the double edge; in $D_o$
they meet different endpoints.  For $D_s$ and $D_o$, the pendant vertices
lie on opposite sides of the cycle formed by the two parallel edges.
The same convention puts the triangle vertex and the pendant vertex of
$L$ on opposite sides of its double-edge cycle.  For $M$, one of the
remaining vertices lies on each side.

\begin{theorem}[Four-point classification]
\label{thm:comb-four-point-classification}
Every reduced four-point planar skeleton has exactly one of the ten
abstract types in \eqref{eq:comb-type-edges}.  The complete count of
oriented cells with individually labelled vertices is given in
Table~\ref{tab:comb-four-point-types}.  There are $115$ cells in all, with
\begin{equation}
 (N_3,N_4,N_5,N_6)=(20,51,36,8).
 \label{eq:comb-total-cells}
\end{equation}
Every cell has trivial label-preserving ribbon automorphism group.
\end{theorem}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{cccccccc}
\toprule
Type & $E$ & $\deg G$ & $(d_f)$ & Zero orders
 & $\operatorname{rank}B_G$ & $\operatorname{rank}df_G$ & Cells \\
\midrule
$S$   & 3 & $(3,1,1,1)$ & $(6)$       & $(4)$       & 3 & 2 & 8 \\
$P$   & 3 & $(2,2,1,1)$ & $(6)$       & $(4)$       & 3 & 1 & 12 \\
$C$   & 4 & $(2,2,2,2)$ & $(4,4)$     & $(2,2)$     & 3 & 1 & 3 \\
$T$   & 4 & $(3,2,2,1)$ & $(3,5)$     & $(1,3)$     & 4 & 2 & 24 \\
$D_s$ & 4 & $(4,2,1,1)$ & $(4,4)$     & $(2,2)$     & 3 & 2 & 12 \\
$D_o$ & 4 & $(3,3,1,1)$ & $(4,4)$     & $(2,2)$     & 3 & 2 & 12 \\
$H$   & 5 & $(3,3,2,2)$ & $(3,3,4)$   & $(1,1,2)$   & 4 & 2 & 12 \\
$L$   & 5 & $(4,3,2,1)$ & $(3,3,4)$   & $(1,1,2)$   & 4 & 2 & 24 \\
$K$   & 6 & $(3,3,3,3)$ & $(3,3,3,3)$ & $(1,1,1,1)$ & 4 & 2 & 2 \\
$M$   & 6 & $(4,4,2,2)$ & $(3,3,3,3)$ & $(1,1,1,1)$ & 4 & 2 & 6 \\
\bottomrule
\end{tabular}
\caption{All reduced normal-ordered four-point skeletons.  Vertex degrees
are listed as unordered partitions.  The cell count includes all
assignments of the fixed labels $1,2,3,4$ and all inequivalent oriented
ribbon embeddings.  Zero orders refer to the dual Strebel differential.  The generic
projection ranks are proved in Theorem~\ref{thm:four-point-projection-rank};
for $K$ and $M$ the stated rank holds everywhere.}
\label{tab:comb-four-point-types}
\end{table}

\begin{proof}
By \eqref{eq:comb-defect}, $3\leq E\leq6$.

For $E=3$, the graph is a tree on four vertices.  Its only abstract types
are $S$ and $P$.  A star has four choices of centre and two cyclic orders
of its three distinct leaves, giving eight cells.  A path has
$4!/2=12$ labelings and a unique cyclic order at every vertex.  Both
types have one face of degree six.

For $E=4$, the connected graph is unicyclic.  Since loops are excluded,
its unique cycle has length two, three, or four.  A length-four cycle
gives $C$, with $(4-1)!/2=3$ labelings.  A length-three cycle gives $T$.
There are four choices of the pendant vertex, three choices of its
attachment vertex, and two cyclic orders at the degree-three vertex,
giving $24$ cells.  The face degrees are three and five.

For a length-two cycle, each complementary disc must contain another
vertex; otherwise the cycle bounds an empty digon.  Hence each disc
contains exactly one of the two remaining vertices.  Each must be
attached directly to one of the endpoints of the cycle.  This gives
$D_s$ or $D_o$.  In either case there are six choices of the double-edge
endpoint pair and two choices of the attachment data.  For each such
choice the reduced oriented embedding is unique: exchanging the two
temporarily distinguished parallel edges identifies the two apparent
mirror choices.  Thus each type gives $12$ cells.  Both faces have
degree four.

For $E=6$, every face is triangular.  If the graph is simple, it is
$K_4$, whose labelled planar rotation systems are the two opposite
orientations.  Otherwise choose two parallel edges with endpoints
$u,v$.  Their union is a Jordan curve, and each side must contain at
least one other vertex, because an empty side would contain a digon.
The two other vertices therefore lie on opposite sides.  A third
parallel edge is impossible: three parallel arcs would require a
further vertex in each of three complementary regions.  Triangulating
each of the two discs forces its interior vertex to be joined to both
$u$ and $v$.  This is precisely type $M$.  Its embedding is unique for
each of the six choices of the double-edge endpoint pair.  Thus there
are two cells of type $K$ and six of type $M$.

For $E=5$, the face degrees must be $(3,3,4)$.  The degree-four face has
at least three distinct boundary vertices.  Indeed, a boundary walk
alternating between only two vertices would require four distinct
parallel edges: an edge appearing twice on the same face boundary is a
bridge, and cannot have a parallel companion.  Four such parallel edges
leave only one additional edge, which cannot connect both remaining
vertices.  This contradicts connectedness.

A quadrilateral boundary with three or four distinct vertices admits a
diagonal joining distinct opposite vertices and splitting it into two
triangles.  Inserting this edge produces one of the already classified
six-edge maps.  Deleting an edge of $K$ produces $H$.  Deleting one of
the parallel edges of $M$ also produces $H$, while deleting any of its
other edges produces $L$.  Thus these are the only five-edge types.
For $H$, the missing edge has six choices, and the three distinguishable
paths between its degree-three vertices have two planar cyclic orders,
giving $12$ cells.  For $L$, choose the double-edge pair in six ways,
the triangle vertex among the other two vertices in two ways, and the
endpoint carrying the pendant edge in two ways.  The reduced embedding
is then unique, giving $24$ cells.

The stated face partitions follow either from these constructions or
from Euler's identity.  Zero orders are the face degrees minus two.
Automorphism triviality follows from
Proposition~\ref{prop:comb-exact-weight}.  The incidence ranks follow
from Proposition~\ref{prop:comb-incidence-rank} below.  Adding the cell
counts gives \eqref{eq:comb-total-cells}.
\end{proof}

The classification supplies a useful distinction between graph type and
spacetime monomial.  For example, type $M$ has two non-homotopic edges
joining vertices $1,2$.  Their individual Schwinger variables remain
independent even when both edges have multiplicity one.  Replacing them
by a single edge of multiplicity two changes the ribbon topology and
the dimension of its Strebel cell.

\subsection{Exact low-charge correlators}
\label{subsec:comb-low-charge}

Set
\begin{equation}
 A=\Delta_{12}\Delta_{34},\qquad
 B=\Delta_{13}\Delta_{24},\qquad
 C=\Delta_{14}\Delta_{23}.
 \label{eq:comb-channel-monomials}
\end{equation}
The classification and the weight formula give
\begin{equation}
 G^{(0)}_{2222}=4(AB+AC+BC)
 \label{eq:comb-G2222}
\end{equation}
and
\begin{equation}
 \begin{split}
 G^{(0)}_{3333}
 ={}&18ABC\\
 &+9\bigl(A^2B+A^2C+B^2A+B^2C+C^2A+C^2B\bigr).
 \end{split}
 \label{eq:comb-G3333}
\end{equation}
For $2222$, the only possible skeletons are the three labelled four-cycles
with every multiplicity equal to one.  Each has $2^4=16$ labelled
pairings and normalized coefficient four.  For $3333$, the two oriented
$K_4$ cells each have multiplicity one on every edge and $3^4=81$
labelled pairings.  Their combined normalized coefficient is eighteen.
The other six terms come from the three four-cycles, each admitting the
two alternating multiplicity assignments $(1,2,1,2)$ and $(2,1,2,1)$.
Each has normalized coefficient nine.

In particular, the coefficient of a single oriented $K_4$ cell is
$9/(16\pi^2)^6$ in inverse-Schwinger coordinates.  If the two cells are
integrated separately, this coefficient is used on each.  The coefficient
$18/(16\pi^2)^6$ applies to their combined total mass, or to a
conjugation-invariant test function integrated on one representative
cell.  For general test functions the two measures are conjugate images;
both terms are retained as in Remark~\ref{rem:mirror-cell-mass}.

\subsection{A generating function over all charges}
\label{subsec:comb-generating}

Let $\mathfrak G_n$ be the finite set of reduced oriented planar skeletons
with the $n\geq3$ vertices individually labelled.  Finiteness follows from
$E\leq3n-6$.  As an identity of formal power series in $t_1,\ldots,t_n$,
\begin{equation}
 \sum_{J_1,\ldots,J_n\geq1}
 \frac{G^{(0)}_{\vec J}(x)}{\sqrt{\prod_iJ_i}}
 \prod_i t_i^{J_i}
 =\sum_{G\in\mathfrak G_n}
 \prod_{e=ij\in E(G)}
 \frac{t_it_j\Delta_{ij}(x)}{1-t_it_j\Delta_{ij}(x)}.
 \label{eq:comb-all-charge-generating}
\end{equation}
Indeed, unique reduction and
\eqref{eq:comb-one-skeleton-weight} reduce the coefficient on the left
to a sum over positive multiplicities with $B_Gm=J$.  Each edge then
contributes the independent geometric series
$\sum_{m_e\geq1}(t_it_j\Delta_{ij})^{m_e}$.  Distinct non-homotopic
edges with the same endpoints give distinct factors on the right.
For $n=4$, the right side is a finite sum over the $115$ cells of
Theorem~\ref{thm:comb-four-point-classification}.

\section{Finite Strebel measures and perimeter integration}
\label{sec:finite-measures}

Fix $n\geq3$, and let $\mathfrak G_n$ be the reduced labelled skeletons from
Section~\ref{sec:comb-reduction}.  The Strebel correspondence
\cite{Strebel,Kontsevich} associates to the dual metric graph
$G^\vee$ a unique marked sphere and positive perimeters.  We write
\begin{equation}
 \mathfrak S_G:(0,\infty)^{E(G)}\longrightarrow
 \mathcal M_{0,n}^{\rm dec}
 :=\mathcal M_{0,n}\times(0,\infty)^n,
 \qquad f_G=\pi\circ\mathfrak S_G,
 \label{eq:strebel-map}
\end{equation}
where $\pi$ forgets the perimeters and the length of the dual edge is
$\ell_e=\sigma_e$.  At puncture $i$ the differential has principal part
$-p_i^2\,dw^2/(4\pi^2w^2)$ in a local coordinate.  Zero orders and
perimeters are those in Proposition~\ref{prop:comb-dimension}.

\begin{theorem}[Finite positive pushforward]
\label{thm:finite-pushforward}
For fixed positive integer degrees and pairwise distinct Euclidean
insertion points, define
\begin{align}
 d\mu_{G,m}(\ell;x)
 &=\frac{\sqrt{\prod_iJ_i}}{(16\pi^2)^M}
   \prod_{e=ij}
   \frac{\ell_e^{m_e-1}}{\Gamma(m_e)}
       e^{-\lambda_e\ell_e}\,d\ell_e,
 &\lambda_e&=|x_{ij}|^2/4,\label{eq:physical-edge-measure}\\
 \mathcal W_{\mathbf J}
 &=\sum_{\substack{G\in\mathfrak G_n,\ m\in\mathbb Z_{>0}^{E(G)}\\B_Gm=J}}
      (\mathfrak S_G)_*\mu_{G,m},
 &\nu_{\mathbf J}&=\pi_*\mathcal W_{\mathbf J}.
 \label{eq:total-strebel-measures}
\end{align}
Both sums define finite positive Radon measures, and
\begin{equation}
 \mathcal W_{\mathbf J}(\mathcal M_{0,n}^{\rm dec})
 =\nu_{\mathbf J}(\mathcal M_{0,n})
 =G^{(0)}_{\mathbf J}(x).
 \label{eq:mass-reconstruction}
\end{equation}
They therefore also define distributions of order zero.  Pairing them
with the constant function $1$ is legitimate as integration of a bounded
function against a finite measure.
\end{theorem}

\begin{proof}
There are finitely many reduced skeletons since $E\leq3n-6$, and for
fixed degrees there are finitely many positive multiplicity assignments.
Each $\lambda_e$ is strictly positive.  The gamma integral gives
\[
 \mu_{G,m}((0,\infty)^E)
 =\frac{\sqrt{\prod_iJ_i}}{(16\pi^2)^M}
       \prod_e\lambda_e^{-m_e}
 =\sqrt{\prod_iJ_i}\prod_{e=ij}\Delta_{ij}^{m_e}.
\]
Continuity of the Strebel map makes its pushforward a finite Borel
measure; on these locally compact, second-countable moduli spaces such
measures are Radon.  Summing the exact skeleton weights proves
\eqref{eq:mass-reconstruction}.  Finite total mass allows every bounded
measurable test function, including $1$.
\end{proof}

The geometry of $f_G$ determines the Lebesgue type of this measure after
perimeter integration.
The source measure can be studied at arbitrary positive real shapes
$m_e$ as well; the integer constraints $B_Gm=J$ are imposed when a
field-theory correlator is asserted.

\subsection{Removing the common scale}

The map $f_G$ is invariant under common rescaling of all edge lengths.
Write $\ell_e=r a_e$, where $r>0$, $a_e>0$, and $\sum_ea_e=1$.
Let $d^{E-1}a$ denote the coordinate volume obtained by eliminating one
$a_e$ on this open simplex.  For a general source
$C\prod_e\ell_e^{m_e-1}e^{-\lambda_e\ell_e}d\ell_e/\Gamma(m_e)$,
set $M:=\sum_e m_e$.  The exact scale integral gives
\begin{equation}
 \nu_{G,m,\lambda}
 =C\Gamma(M)(f_G)_*
 \left[
  \frac{\prod_e a_e^{m_e-1}}
       {\prod_e\Gamma(m_e)(\sum_e\lambda_ea_e)^M}
       \,d^{E-1}a
 \right].
 \label{eq:scale-integrated-general}
\end{equation}
For the physical parameters this becomes
\begin{equation}
 \nu_{G,m}
 =\frac{\sqrt{\prod_iJ_i}\,\Gamma(M)}{(4\pi^2)^M}
 (f_G)_*
 \left[
 \frac{\prod_e a_e^{m_e-1}}
      {\prod_e\Gamma(m_e)(\sum_{e=ij}a_e|x_{ij}|^2)^M}
 \,d^{E-1}a\right].
 \label{eq:scale-integrated-physical}
\end{equation}
The Jacobian is $r^{E-1}$, and the remaining power is $r^{M-1}$,
which proves both formulas.
In particular,
\begin{equation}
 \operatorname{rank}df_G\leq\min\{E-1,2n-6\}.
 \label{eq:scale-rank-bound}
\end{equation}
Thus $E\geq2n-5$ is necessary for an individual cell to give an
absolutely continuous measure on $\mathcal M_{0,n}$.  It is not a
sufficient condition, as the four-cycle example will show.

\subsection{Relabelling and conjugation}

\begin{proposition}[Relabelling and conjugation]
\label{prop:measure-covariance}
Let $c$ denote complex conjugation on the marked genus-zero moduli
space.  Reversing every cyclic order of a skeleton $G$ produces its
mirror $G^{\mathrm{op}}$.  Under the natural identification of their
edges, with the same shapes and rates,
\begin{equation}
 \nu_{G^{\mathrm{op}},m,\lambda}
       =c_*\nu_{G,m,\lambda}.
 \label{eq:cell-conjugation-covariance}
\end{equation}
In particular, the complete physical measure satisfies
$c_*\nu_{\mathbf J}(x)=\nu_{\mathbf J}(x)$.

For $\sigma\in S_n$, put
$(\sigma J)_i=J_{\sigma^{-1}(i)}$ and
$(\sigma x)_i=x_{\sigma^{-1}(i)}$, and let $R_\sigma$ be the
corresponding relabelling of marked points on moduli space.  Then
\begin{equation}
 \nu_{\sigma\mathbf J}(\sigma x)
       =(R_\sigma)_*\nu_{\mathbf J}(x).
 \label{eq:permutation-measure-covariance}
\end{equation}
\end{proposition}

\begin{proof}
Conjugating the flat-cylinder construction reverses the cyclic orders
of the critical graph and leaves all metric lengths and face labels
unchanged.  Strebel uniqueness gives
$f_{G^{\mathrm{op}}}=c\circ f_G$.  Their source measures agree
under the edge identification, proving
\eqref{eq:cell-conjugation-covariance}.  The set of physical
cell--multiplicity data is closed under this mirror operation, with
unchanged coefficients, so summation gives conjugation invariance.

Relabelling gives a bijection of compatible skeletons and multiplicities.
The product of external normalization factors is unchanged, and each
edge retains its rate and multiplicity under simultaneous relabelling
of $x$ and $J$.  Naturality of the Strebel construction gives
$f_{\sigma G}=R_\sigma\circ f_G$.  Pushing forward and summing
proves \eqref{eq:permutation-measure-covariance}.
\end{proof}

\subsection{Bipartiteness and square differentials}

\begin{proposition}
\label{prop:bipartite-square}
For a reduced planar skeleton $G$, the following conditions are
equivalent: $G$ is bipartite; every face degree of $G$ is even; every
zero order of its Strebel differential is even; the differential is
a global square of a meromorphic one-form on the sphere.
If $V(G)=A\sqcup B$ is the bipartition, then
\begin{equation}
 \sum_{i\in A}p_i=\sum_{i\in B}p_i,
 \qquad E\leq2n-4.
 \label{eq:bipartite-perimeter-bound}
\end{equation}
\end{proposition}

\begin{proof}
The facial walks of a bipartite graph have even length.  Conversely,
the facial boundaries generate the cycle space of a connected plane
graph over $\mathbb F_2$; if all face degrees are even, every cycle
has even length and the graph is bipartite.  The zero orders are the
face degrees minus two.  On the sphere choose a nonzero meromorphic
one-form $\omega_0$, for example $dw$ in an affine coordinate.  If
the divisor of $q$ is even, then $q/\omega_0^2$ is a meromorphic
function with an even divisor of degree zero.  Since every degree-zero
divisor on the sphere is principal, $q/\omega_0^2=c f^2$ for a
meromorphic function $f$ and a nonzero constant $c$.  Thus
$q=(\sqrt c\,f\omega_0)^2$.  The poles here all have order two.
The perimeter identity follows by summing $p=B_G\ell$ over either
part.  Finally, all face degrees are at least four, so
$2E\geq4(E-n+2)$, giving the bound.
\end{proof}

The residue signs of a square root alternate across the bipartition.
These perimeter relations do not determine the projection rank.  In
particular, the star, path, and four-cycle are all bipartite, while the
star has a two-dimensional image and the other two have one-dimensional
images.  Since $G$ has no loops, its planar dual has no bridges; this
also restricts the portion of the full Strebel decomposition used by
normal-ordered correlators.

\section{Projection to undecorated moduli space}
\label{sec:projection-theory}

Let $\Gamma$ be a connected, loop-free, reduced planar ribbon graph on
$n\geq3$ labelled vertices.  Write $E=E(\Gamma)$ and let
$\mathfrak S_\Gamma:(0,\infty)^E\longrightarrow
\mathcal M_{0,n}\times(0,\infty)^n$ be the inverse Strebel map for the
\emph{dual} metric ribbon graph.  The real-analytic regularity needed
below is recorded explicitly.  In particular, no differentiability
across a change of combinatorial type is assumed.

\begin{lemma}[Analyticity on a fixed metric ribbon cell]
\label{lem:cellwise-analyticity}
On the positive length cone of a fixed stable ribbon type, the map
to the marked Riemann surface and its perimeter vector is real
analytic.  This includes cells with multiple zeros of the Strebel
differential and variable perimeters.
\end{lemma}

\begin{proof}
Label the zeros locally and work on their fixed-multiplicity stratum.
For a nonsquare quadratic differential $q$, let
$\widehat\Sigma\to\Sigma$ be its canonical double cover and let
$v^2=q$.  Remove the preimages of the double poles and use the
anti-invariant relative homology, with the preimages of the zeros as
relative endpoints.  Integrals of $v$ along a basis give holomorphic
local coordinates on this meromorphic differential stratum.  This is
the homological-coordinate construction for differentials with double
poles in \cite[Section 3.3, equations (3.22)--(3.24), and Definition 2.1]
{BertolaKorotkin}.  Cycles around
the poles are included; consequently their periods, and thus the
perimeters, are allowed to vary.

The punctured cover retracts onto its lifted critical graph.  Relative
to all critical vertices, its cellular chain complex has only the
edge group in degree one.  The anti-invariant differences of the two
lifts of each edge therefore give a basis over $\mathbb R$; branch vertices add no
anti-invariant relative degree-zero term.  Their periods are twice
the signed critical edge lengths.  The edge-to-period assignment is therefore an invertible linear map.  Locally in the chosen ribbon type, positive real critical-edge
periods form the Jenkins--Strebel slice.
Composing this linear assignment with the inverse holomorphic period
chart and then forgetting the differential proves real analyticity.

When $q$ is a global square, the canonical cover is disconnected and
one instead uses the ordinary relative period coordinates of the
meromorphic one-form on one component.  On the sphere, with $n$ simple
poles and $k$ distinct zeros, these consist of $n-1$ independent
pole-loop periods and $k-1$ zero-to-zero periods.  Their number is
$n+k-2=|E|$, as required by Euler's formula.  The local period-coordinate
argument is unchanged: cut the punctured surface along a relative
homology basis, use a primitive of the one-form on the cut pieces,
and vary their complex translation identifications.  Fixed zero
multiplicities retain the prescribed cone angles, while the simple-pole
ends vary through their residue periods.  The resulting marked
surface varies holomorphically with these periods; restoring real edge
periods gives the asserted real-analytic map.  In the four-point
square cases used below, the explicit rational-square parametrizations
also supply these charts directly.
\end{proof}

Set
\[
 f_\Gamma=\pi\circ\mathfrak S_\Gamma,
 \qquad
 \pi:\mathcal M_{0,n}\times(0,\infty)^n\longrightarrow\mathcal M_{0,n}.
\]
For $m_e>0$, $\lambda_e>0$, and $C>0$, consider the finite measure
\begin{equation}
 d\mu_{\Gamma,m,\lambda}(\ell)
 =C\prod_{e\in E}
 \frac{\ell_e^{m_e-1}e^{-\lambda_e\ell_e}}{\Gamma(m_e)}\,d\ell_e,
 \qquad
 \nu_{\Gamma,m,\lambda}=(f_\Gamma)_*\mu_{\Gamma,m,\lambda}.
 \label{eq:proj-measures}
\end{equation}
Its total mass is $C\prod_e\lambda_e^{-m_e}$.  The physical weights are
$m_e\in\mathbb Z_{>0}$ and $\lambda_e=x_{s(e)t(e)}^2/4$ at pairwise
distinct Euclidean insertion points.  The undecorated measure
$\nu_{\Gamma,m,\lambda}$ integrates all perimeter variables, including
their linear constraints.

\subsection{A rank criterion and an inheritance principle}

\begin{proposition}[Analytic rank and absolute continuity]
\label{prop:analytic-rank-ac}
Let $U\subset\mathbb R^d$ be connected and open, let $M$ be a
$q$-dimensional real-analytic manifold, and let $f:U\to M$ be
real analytic.  Suppose that $\rho\,du$ is a finite measure with a
locally integrable density.  If $\operatorname{rank}df=q$ at one
point, then $f_*(\rho\,du)$ is absolutely continuous with respect
to every smooth positive density on $M$.

In local Euclidean coordinates on the target, a version of its density is
\begin{equation}
 h(y)=\int_{f^{-1}(y)\cap U_{\mathrm{reg}}}
       \frac{\rho(u)}{J_qf(u)}\,d\mathcal H^{d-q}(u)
 \quad\text{for almost every }y,
 \label{eq:projection-coarea}
\end{equation}
where $U_{\mathrm{reg}}=\{u:\operatorname{rank}df(u)=q\}$ and
$J_qf=\sqrt{\det(df\,df^{\mathsf T})}$.  This assertion makes no
claim that $h$ is bounded or smooth at critical values.
\end{proposition}

\begin{proof}
The analytic section $\bigwedge^qdf$ is nonzero at one point and
hence cannot vanish on any nonempty open set of the connected domain.
On each connected source coordinate ball mapped into a target
chart, at least one maximal minor is therefore a nonzero real-analytic
function.  Its zero set has Lebesgue measure
zero.  A countable chart cover shows that the complement of
$U_{\mathrm{reg}}$ has source measure zero.  On $U_{\mathrm{reg}}$,
the submersion theorem gives local product coordinates.  Fubini's
theorem in those coordinates proves absolute continuity, and a
countable cover proves the global assertion.  The coarea formula,
applied on a countable compact exhaustion, gives
\eqref{eq:projection-coarea}.  Finiteness follows from the assumed
finite total mass.  The argument is local on $M$ and hence is
independent of the chosen smooth positive reference density.
\end{proof}

\begin{lemma}[Inheritance under admissible edge contraction]
\label{lem:rank-inheritance}
Let $\Gamma_0$ be obtained from $\Gamma$ by deleting a set $A$ of
field-theory edges, with the same labelled vertices.  Assume that the
dual edges form a forest and that the resulting metric ribbon graph is
stable.  Equivalently, in the present planar situation it suffices that
$\Gamma\setminus A$ remain connected and reduced.  If
$f_{\Gamma_0}$ has full target rank at one point, then
$f_\Gamma$ has full target rank at some interior point and hence
almost everywhere.
\end{lemma}

\begin{proof}
Write the length variables as $(s,y)$, where $s$ belongs to the deleted
edges.  By the metric ribbon-graph form of the Strebel correspondence
\cite{Strebel,Kontsevich}, the inverse map has a continuous extension to the
admissible face $s=0$, and this extension is
$\mathfrak S_{\Gamma_0}(y)$.  Let $q=\dim_\mathbb R\mathcal M_{0,n}$.
At a full-rank point of $f_{\Gamma_0}$, choose a smooth
$q$-dimensional disk of length vectors $y=y(v)$ on which
$f_{\Gamma_0}$ is a local diffeomorphism.  Shrinking the disk and
choosing target coordinates, its restriction to a closed disk has
nonzero Brouwer degree at every point of a smaller target disk.

Fix $s_*>0$ and put $g_\varepsilon(v)=f_\Gamma(\varepsilon s_*,y(v))$.
Continuity on the compact disk gives uniform convergence
$g_\varepsilon\to g_0$.  Stability of degree implies that, for all
sufficiently small positive $\varepsilon$, the image of
$g_\varepsilon$ contains a nonempty open target disk.  Sard's theorem
therefore gives a point at which $dg_\varepsilon$ has rank $q$.
At that point $df_\Gamma$ has rank $q$.  Cellwise analyticity and the
argument in Proposition~\ref{prop:analytic-rank-ac} prove the final
assertion.  Only continuity at the contracted face was used.
\end{proof}

\subsection{The rank of every four-point skeleton}

Hereafter $n=4$ and
$\mathcal M_{0,4}=\mathbb C\setminus\{0,1\}$, with the four
labelled punctures at $(0,1,\eta,\infty)$.  Overall rescaling of all
lengths leaves $\eta$ unchanged.

The two tree maps are computed explicitly in
Propositions~\ref{prop:sa-star} and~\ref{prop:sa-path} below.  The
normalized star simplex maps real-analytically onto a half-plane,
whereas the path cross ratio is $\cosh^2(u+v)$ for $u,v>0$.
These have ranks two and one, respectively.  The cycle calculation
in Corollary~\ref{cor:sa-square-delta} has rank one everywhere.

\begin{lemma}[A square differential with a monogon face]
\label{lem:square-differential-leaf}
Suppose that the critical graph has two vertices of valence four and
four labelled faces.  If its dual field-theory skeleton has a leaf,
then its projection to $\mathcal M_{0,4}$ is a submersion.
\end{lemma}

\begin{proof}
All zero and pole orders are even, so on the sphere the quadratic
differential is a global square.  Locally write it as
\[
 q=-\frac{1}{4\pi^2}\omega^2,
 \qquad
 \omega=\left(\frac{r_0}{z}+
               \frac{r_1}{z-1}+
               \frac{r_\eta}{z-\eta}\right)dz,
 \qquad r_\infty=-r_0-r_1-r_\eta.
\]
The residues are nonzero real numbers of locally fixed signs, and their
absolute values are the perimeters.  Let $c_+$ and $c_-$ be the two
distinct simple zeros of $\omega$.  All its absolute periods are
purely imaginary.  Thus, within this zero stratum, the only relative
real-period condition is
\begin{equation}
 H(\eta,r)=
 \sum_{j\in\{0,1,\eta\}}r_j
   \log\left|\frac{c_+-z_j}{c_--z_j}\right|=0.
 \label{eq:proj-height-condition}
\end{equation}
Here $z_0=0$, $z_1=1$, and $z_\eta=\eta$.  Equivalently,
$H=\operatorname{Re}\int_{c_-}^{c_+}\omega$; its value is independent
of the path because the residues are real.  Positivity of the critical
edge lengths and the fixed ribbon type are open conditions in this
real-period locus.  The period-coordinate chart in
Lemma~\ref{lem:cellwise-analyticity} identifies this locus locally
and real analytically with the positive edge-length cell.

The endpoint terms disappear when the residues vary, because
$\omega(c_\pm)=0$.  Hence
\begin{equation}
 \frac{\partial H}{\partial r_j}=
 \log\left|\frac{c_+-z_j}{c_--z_j}\right|.
 \label{eq:proj-height-gradient}
\end{equation}
If all three derivatives vanished, the punctures $0,1,\eta$ would
lie on the perpendicular bisector of the segment joining $c_+$ and
$c_-$.  The first two punctures force this line to be the real axis;
therefore $\eta$ is real and $c_- =\overline{c_+}$, with the zeros
nonreal.  Complex conjugation would preserve the differential and all
four labelled faces while interchanging its two critical vertices.

A leaf of the dual skeleton is a monogon face of the critical graph.
Its boundary is a single loop based at one critical vertex.
Conjugation cannot preserve that labelled face while sending its
unique boundary vertex to the other vertex.  This contradiction proves
$d_rH\ne0$.  The implicit function theorem now solves
\eqref{eq:proj-height-condition} for one residue under arbitrary small
variations of the complex modulus.  The projection is consequently a
submersion.  This proof works at real as well as nonreal values of
$\eta$.
\end{proof}

\begin{theorem}[Complete four-point projection-rank classification]
\label{thm:four-point-projection-rank}
Among connected, loop-free, reduced planar ribbon graphs on four
labelled vertices, the path $P_4$ and the cycle $C_4$ have projection
rank one.  Every other type has projection rank two almost everywhere.
For the six-edge types $K$ and $M$, the rank is two at every point.
In particular, every positive Schwinger measure on a type other than
$P_4$ or $C_4$ has an absolutely continuous undecorated pushforward.
The path and cycle pushforwards are absolutely continuous with respect
to one-dimensional Lebesgue measure on their respective real
cross-ratio intervals and have no atoms.
\end{theorem}

\begin{proof}
Use the ten types and counts in
Table~\ref{tab:comb-four-point-types}.  The tree and cycle statements
follow from Propositions~\ref{prop:sa-star}, \ref{prop:sa-path}, and
Corollary~\ref{cor:sa-square-delta}.
Both $D_s$ and
$D_o$ have a leaf and critical zero orders $(2,2)$, so
Lemma~\ref{lem:square-differential-leaf} applies.  Types $T,H,L,K,M$ contain a star as a connected spanning subgraph.  Deleting
their other edges contracts a forest in the dual graph.  Their full
generic rank follows from Lemma~\ref{lem:rank-inheritance}.
Proposition~\ref{prop:analytic-rank-ac} proves absolute continuity
in rank two.  In rank one, the scalar coarea formula on the real
interval gives absolute continuity there and rules out atoms.
The everywhere rank assertion for the maximal types $K$ and $M$
follows from the independent period argument in
Corollary~\ref{cor:maximal-cell-submersion}.
\end{proof}

\begin{remark}
Critical zero orders and bipartiteness do not determine projection
rank.  The star and path both have zero partition $(4)$ and bipartite
field-theory skeletons, but their ranks differ.  Likewise, the cycle and the
two double-edge types have partition $(2,2)$ and are bipartite, while
only the cycle has rank one.  The relevant information includes the
ribbon topology.  These examples also distinguish codimension in
decorated moduli space from singularity after perimeter integration.
\end{remark}

\subsection{The real cross-ratio locus}

\begin{proposition}[The real locus of every four-point cell]
\label{prop:four-point-real-locus}
Let $G$ be one of the reduced oriented four-point skeletons, with
fixed vertex labels and positive lengths $\ell$.  An
\emph{orientation-reversing ribbon automorphism} fixes the vertex
labels, preserves edge incidence, and reverses every cyclic order.
Then $f_G(\ell)\in\mathbb R\setminus\{0,1\}$ if and only if
$(G,\ell)$ admits such an automorphism preserving all lengths.
Consequently the complete classification is
\begin{equation}
 f_G^{-1}(\mathbb R\setminus\{0,1\})=
 \begin{cases}
  (0,\infty)^{E(G)},&G\text{ has type }P\text{ or }C,\\
  \varnothing,&G\text{ has type }S,T,H,\text{ or }K,\\
  \{\ell_{12_a}=\ell_{12_b}\},&G\text{ has type }D_s,D_o,L,\text{ or }M,
 \end{cases}
 \label{eq:four-point-real-locus}
\end{equation}
where the last line uses the representatives in
\eqref{eq:comb-type-edges}.  Each oriented cell of type $S,T,H,K$
therefore projects into one open half-plane.  For each of
$D_s,D_o,L,M$, the two length half-cones
$\ell_{12_a}>\ell_{12_b}$ and $\ell_{12_a}<\ell_{12_b}$ project
into opposite open half-planes.
\end{proposition}

\begin{proof}
If $\eta=f_G(\ell)$ is real, complex conjugation fixes the four
labelled punctures $0,1,\eta,\infty$ and their prescribed positive
perimeters.  The conjugate differential is Strebel with the same
data.  Uniqueness therefore makes the critical graph invariant under
conjugation, with all metric lengths preserved.  Passing to its dual
gives the asserted orientation-reversing automorphism of $G$.

Conversely, an orientation-reversing metric ribbon automorphism of
the dual critical graph extends through the flat-cylinder construction
to an antiholomorphic automorphism of the marked sphere.  Fixing the
labelled points $0,1,\infty$ forces this automorphism to be complex
conjugation.  Since it also fixes the fourth labelled point, $\eta$
is real.  This proves the equivalence.

For $P$ and $C$, every vertex has degree at most two, so the identity
on the graph reverses its cyclic orders and preserves every metric.
For the simple types $S,T,H,K$, fixing all vertex labels fixes every
edge and every dart.  Each has a vertex of degree at least three,
whose cyclic order cannot be reversed by the identity.  They have
no orientation-reversing labelled automorphism.

For the four remaining types, the two parallel edges are the only
edges that a labelled graph automorphism can interchange.  Swapping
their endpoint darts reverses the cyclic orders in the prescribed
reduced embedding and fixes all remaining darts.  It is the unique
orientation-reversing labelled automorphism: the composition of two
such automorphisms would be an orientation-preserving one, which is
trivial by Proposition~\ref{prop:comb-exact-weight}.  It preserves
the metric precisely when $\ell_{12_a}=\ell_{12_b}$.  This proves
\eqref{eq:four-point-real-locus}.

The positive length cones and each of the two stated half-cones are
connected.  Continuity and the absence of real image points make the
sign of $\Im f_G$ constant on each.  The parallel-edge swap changes
$f_G$ to its complex conjugate, so the two half-cones have opposite
signs.
\end{proof}

\begin{remark}[Mirror sectors and total mass]
\label{rem:mirror-cell-mass}
Let $G^{\mathrm{op}}$ be obtained by reversing every cyclic order,
with corresponding edge lengths, shapes, and rates identified, and
write $\iota(\eta)=\overline\eta$.  Naturality of the Strebel
construction gives
\[
 f_{G^{\mathrm{op}}}=\iota\circ f_G,
 \qquad \nu_{G^{\mathrm{op}},m,\lambda}
                  =\iota_*\nu_{G,m,\lambda}.
\]
Thus the two oriented $K_4$ sectors have equal total masses and lie
in opposite open half-planes.  For a bounded measurable test function
$\varphi$, their combined contribution is
\[
 \int\bigl[\varphi(\eta)+\varphi(\overline\eta)\bigr]
           \,d\nu_{K,m,\lambda}(\eta).
\]
The coefficient of a single oriented sector can be doubled when
computing its total mass or integrating a conjugation-invariant test
function.  A general test-function integral retains both terms.
\end{remark}

\subsection{A complete criterion in terms of the operator degrees}

Let $\mathbf J=(J_1,J_2,J_3,J_4)\in\mathbb Z_{>0}^4$, and put
$M=\frac12\sum_iJ_i$.  Let $\nu_{\mathbf J}$ denote the sum of the
undecorated pushforwards over all compatible planar skeletons and
positive integer multiplicities.  All sector coefficients are
positive.  This positivity is essential below: distinct singular
sectors cannot cancel.

\begin{lemma}[Nonvanishing of the connected planar sector]
\label{lem:four-point-nonzero}
The measure $\nu_{\mathbf J}$ is nonzero if and only if
\begin{equation}
 M\in\mathbb Z,\qquad M\geq3,\qquad \max_iJ_i\leq M.
 \label{eq:four-point-nonzero-conditions}
\end{equation}
\end{lemma}

\begin{proof}
An admissible Wick graph has $M$ edges, is loop-free, and is connected
on four vertices.  These facts imply all three conditions.

Conversely, arrange $2M$ half-edge slots on a circle as four consecutive
blocks of sizes $J_i$.  Pair each slot with the slot $M$ positions
away.  No pair lies in one block, because every block has at most
$M$ consecutive slots.  This realizes a loop-free multigraph with the
specified degrees.  If it is disconnected, positivity of all degrees
forces exactly two components, each on two vertices.  Since $M\geq3$,
one component has at least two parallel edges.  Remove one edge from
each component and reconnect their four endpoints by two cross edges.
The degrees are unchanged and the new multigraph is connected: the
component with at least two edges retains an edge joining its vertices,
and the cross edges attach the other two vertices to it.

Every simple graph on four vertices is a subgraph of planar $K_4$.
Embed the underlying simple graph in the sphere and replace its edges
by narrow parallel ribbons according to their multiplicities.  This
produces a planar ribbon graph of the required degrees and hence an
admissible connected planar Wick contraction.
\end{proof}

\begin{proposition}[Allowed multiplicities in the singular sectors]
\label{prop:singular-sector-multiplicities}
For a path with vertex order $a$--$b$--$c$--$d$, positive integer
multiplicities exist exactly when
\begin{equation}
 J_a+J_c=J_b+J_d,
 \qquad J_b>J_a.
 \label{eq:path-charge-condition}
\end{equation}
They are then unique:
\[
 m_{ab}=J_a,\qquad m_{bc}=J_b-J_a=J_c-J_d,
 \qquad m_{cd}=J_d.
\]
For a cycle with cyclic order $a,b,c,d$, positive integer
multiplicities exist exactly when
\begin{equation}
 J_a+J_c=J_b+J_d,
 \qquad \min_iJ_i\geq2.
 \label{eq:cycle-charge-condition}
\end{equation}
When they exist, there are exactly $\min_iJ_i-1$ choices.  They are
parametrized by
\begin{align*}
 m_{ab}&=t,&m_{bc}&=J_b-t,\\
 m_{cd}&=J_c-J_b+t,&m_{da}&=J_a-t,
\end{align*}
where
\[
 \max(0,J_b-J_c)<t<\min(J_a,J_b),\qquad t\in\mathbb Z.
\]
\end{proposition}

\begin{proof}
The displayed formulas follow successively from the four vertex-degree
equations.  In the cycle case, the length of the open interval for
$t$ is
\[
 \min(J_a,J_b)-\max(0,J_b-J_c)=\min_iJ_i
\]
under the balance condition.  Its integral endpoints give precisely
$\min_iJ_i-1$ interior integers.
\end{proof}

\begin{theorem}[Charge classification of the Lebesgue decomposition]
\label{thm:charge-lebesgue-classification}
Assume \eqref{eq:four-point-nonzero-conditions}.  The finite positive
measure $\nu_{\mathbf J}$ has an atomless Lebesgue decomposition
\[
 \nu_{\mathbf J}=\nu_{\mathbf J}^{\mathrm{ac}}
                  +\nu_{\mathbf J}^{\mathrm{s}}
\]
with respect to area measure on $\mathcal M_{0,4}$.  Its singular part
is a finite sum of measures with densities along real cross-ratio
intervals.  The following statements are equivalent:
\begin{enumerate}
 \item $\nu_{\mathbf J}^{\mathrm{s}}\ne0$;
 \item the four degrees admit a two-against-two balance,
       $J_a+J_c=J_b+J_d$ for a permutation $(a,b,c,d)$;
 \item after sorting them as $a\leq b\leq c\leq d$, one has
       $a+d=b+c$.
\end{enumerate}
Moreover,
\begin{equation}
 \nu_{\mathbf J}^{\mathrm{ac}}=0
 \quad\Longleftrightarrow\quad
 \{J_1,J_2,J_3,J_4\}=\{1,1,2,2\}
 \ \text{or}\ \{2,2,2,2\}.
 \label{eq:pure-singular-charge-list}
\end{equation}
Thus every nonzero four-point function with $M\geq5$ has a nonzero
absolutely continuous worldsheet component.  For $M\geq5$ it is
purely absolutely continuous precisely when there is no
two-against-two balance; otherwise it has both components.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:four-point-projection-rank} identifies the singular
part exactly with the allowed path and cycle sectors.  These sectors
are atomless.  The remaining sectors are absolutely continuous, and
positivity prevents cancellation.  Their degree conditions in
Proposition~\ref{prop:singular-sector-multiplicities} show that a
balance is necessary.

Suppose that a balance holds.  If the four degrees are not all equal,
choose an unequal pair from opposite parts of the balanced partition
and orient the path so that the larger is an internal degree and the
smaller is an endpoint degree.  The other internal-minus-endpoint
difference is the same positive integer, so an admissible path exists.
If all four degrees equal $k$, nonvanishing excludes $k=1$ and a cycle
exists for every $k\geq2$.  This proves the first equivalence.  The
equivalence with the sorted condition is elementary: the other two
possible pairings of four sorted numbers either force all four to be
equal or force $a=b$ and $c=d$, and in both cases $a+d=b+c$ follows.

It remains to determine when an absolutely continuous sector exists
in the balanced case.  Sort the degrees as $a\leq b\leq c\leq d$.
If $a<b$, attach a leaf of degree $a$ to the vertex of degree $d$.
Make a triangle on the remaining three vertices, of degrees $b,c,d$,
with edge multiplicities
\[
 m_{bc}=a,\qquad m_{bd}=b-a,\qquad m_{cd}=c-a.
\]
All are positive, and the degree of the last vertex is
$a+(b-a)+(c-a)=b+c-a=d$.  This is a type-$T$ sector, with an
absolutely continuous pushforward.

If $a=b$, the balance gives $c=d$.  When $a=1$ and $c\geq3$,
take the type $D_o$: the two degree-one leaves attach to different
degree-$c$ vertices, and its two nonhomotopic middle edges have
multiplicities $1$ and $c-2$.  When $a\geq2$ and $c>a$, use a
diamond with the two degree-$a$ vertices nonadjacent.  Its four spokes
have multiplicities $(1,a-1)$ and $(a-1,1)$, and its central edge has
multiplicity $c-a$.  All these sectors have rank two.  Finally, if
$a=b=c=d\geq3$, choose a $K_4$ with multiplicities $a-2$ on one
opposite pair of edges and $1$ on the remaining four edges.

The only balanced nonzero cases not covered are $(1,1,2,2)$ and
$(2,2,2,2)$.  In the first case $M=3$, so every connected graph is a
tree and its degrees force a path.  In the second case every vertex
has degree two.  A connected loop-free multigraph on these four
vertices must therefore be a four-cycle.  Both measures are purely
singular.  If the degrees are unbalanced, the singular part is zero
and nonvanishing already forces a nonzero absolutely continuous
part.  This completes the classification.
\end{proof}

\begin{corollary}[The exact mass of the singular component]
\label{cor:singular-mass}
Write $\Delta_{ij}=(4\pi^2x_{ij}^2)^{-1}$.  Let $\mathcal P$ be the
twelve Hamiltonian paths on the four labels, with a path and its
reversal identified, and let $\mathcal C$ be the three four-cycles,
with cyclic shifts and reversal identified.  Restrict these sets to
the degree-compatible elements from
Proposition~\ref{prop:singular-sector-multiplicities}.  For
$P=(a,b,c,d)$ put
\[
 W_P=\Delta_{ab}^{J_a}\Delta_{bc}^{J_b-J_a}
             \Delta_{cd}^{J_d}.
\]
For $C=(a,b,c,d)$ put
\begin{align*}
 t_C&=\max(0,J_b-J_c)+1,& k&=\min_iJ_i-1,\\
 R_C&=\frac{\Delta_{ab}\Delta_{cd}}
            {\Delta_{bc}\Delta_{da}},&
 W_C&=\Delta_{ab}^{t_C}\Delta_{bc}^{J_b-t_C}
       \Delta_{cd}^{J_c-J_b+t_C}\Delta_{da}^{J_a-t_C}.
\end{align*}
Then
\begin{equation}
 \nu_{\mathbf J}^{\mathrm{s}}(\mathcal M_{0,4})
 =\sqrt{\prod_iJ_i}\left(
     \sum_{P\in\mathcal P_{\mathrm{adm}}}W_P
    +\sum_{C\in\mathcal C_{\mathrm{adm}}}W_C \mathcal G_k(R_C)
                         \right),
 \label{eq:exact-singular-mass}
\end{equation}
where
\[
 \mathcal G_k(R)=\sum_{j=0}^{k-1}R^j
       =\begin{cases}(1-R^k)/(1-R),&R\ne1,\\k,&R=1.\end{cases}
\]
In particular, the exact fraction of singular worldsheet mass is the
right-hand side of \eqref{eq:exact-singular-mass} divided by the
connected planar correlator.  Its computation requires no inversion
of a Strebel period map.
\end{corollary}

\begin{proof}
Each oriented, vertex-labelled four-point skeleton and positive
multiplicity assignment has field-theory weight
$\sqrt{\prod_iJ_i}\prod_e\Delta_e^{m_e}$ by
\eqref{eq:comb-one-skeleton-weight}.  There is one oriented ribbon
cell for each labelled path or cycle.  A path has its unique allowed
multiplicity assignment.  For a cycle, increasing $t$ by one
multiplies its weight by $R_C$, and there are $k$ allowed values.
Summing the resulting geometric progression proves the formula.
\end{proof}

\section{Equal degrees: exact masses, stability, and large-degree limits}
\label{sec:equal-charge}

The degree classification can be strengthened to a quantitative theorem
when $\mathbf J=(k,k,k,k)$.  Throughout this section $k\geq2$ and
\begin{equation}
 A=\Delta_{12}\Delta_{34},\qquad
 B=\Delta_{13}\Delta_{24},\qquad
 C=\Delta_{14}\Delta_{23}.
 \label{eq:equal-charge-channels}
\end{equation}
All three variables are strictly positive.  Let $h_j$ denote the complete
homogeneous polynomial of degree $j$ in its displayed variables, with
$h_0=1$ and $h_j=0$ for $j<0$.  Define
\begin{align}
 I_k(A,B,C)
 &=\sum_{\substack{a,b,c\geq1\\a+b+c=k}}A^aB^bC^c
   =ABC\,h_{k-3}(A,B,C),\label{eq:equal-charge-interior}\\
 S_k(A,B,C)
 &=\sum_{\{U,V\}\subset\{A,B,C\}}
     \sum_{r=1}^{k-1}U^rV^{k-r}.
 \label{eq:equal-charge-boundary}
\end{align}
The outer sum has the three unordered pairs of the three named
variables, even when some numerical values coincide.

\subsection{Exact masses and the sharp lower bound}

\begin{theorem}[Exact equal-degree mass decomposition]
\label{thm:equal-charge-masses}
The only compatible reduced types are the four-cycle $C$ and the
tetrahedral type $K$.  The latter is absent at $k=2$.  Their masses are
\begin{align}
 \nu_{kkkk}^{\mathrm{ac}}(\mathcal M_{0,4})&=2k^2 I_k(A,B,C),
 \label{eq:equal-charge-ac-mass}\\
 \nu_{kkkk}^{\mathrm{s}}(\mathcal M_{0,4})&=k^2 S_k(A,B,C).
 \label{eq:equal-charge-singular-mass}
\end{align}
Consequently
\begin{equation}
 \begin{split}
 G^{(0)}_{kkkk}
 =k^2\bigl[2h_k(A,B,C)&-h_k(A,B)\\
                       &-h_k(A,C)-h_k(B,C)\bigr].
 \end{split}
 \label{eq:equal-charge-full-correlator}
\end{equation}
Each pair sum in $S_k$ is explicitly
\begin{equation}
 \sum_{r=1}^{k-1}U^rV^{k-r}
 =\begin{cases}
 UV\dfrac{U^{k-1}-V^{k-1}}{U-V},&U\ne V,\\[6pt]
 (k-1)U^k,&U=V.
 \end{cases}
 \label{eq:equal-charge-geometric}
\end{equation}
\end{theorem}

\begin{proof}
A leaf would have multiplicity $k$ on its incident edge, exhausting
the entire degree of its neighbour.  That neighbour could have no
other incident edge, contradicting connectedness on four vertices.
Thus all six types with a leaf are excluded.  Among the remaining
types, the diamond $H$ and the double-hub triangulation $M$ have two
nonadjacent outer vertices whose combined degree equals the combined
degree of the two hubs.  Subtracting the two sums gives twice the
total multiplicity of edges joining the hubs.  This would have to be
zero, excluding both types.

For $K_4$, the four equal degree equations imply equality of opposite
edge multiplicities.  Write these values as $a,b,c\geq1$, with
$a+b+c=k$.  Their propagator monomial is $A^aB^bC^c$.
There are two oriented labelled $K_4$ cells, each of coefficient
$\sqrt{k^4}=k^2$, and each has an absolutely continuous pushforward.
This proves \eqref{eq:equal-charge-ac-mass}.

For a four-cycle, the multiplicities alternate between $r$ and $k-r$,
where $1\leq r\leq k-1$.  The three labelled cycles give the three
unordered pairs of $A,B,C$.  Each is singular and has coefficient
$k^2$, proving \eqref{eq:equal-charge-singular-mass}.  In
$2h_k(A,B,C)-\sum_{\{U,V\}}h_k(U,V)$, pure powers cancel,
monomials with exactly two positive exponents have coefficient one,
and those with three positive exponents have coefficient two.
This proves \eqref{eq:equal-charge-full-correlator}.  The remaining
formula is the finite geometric sum.
\end{proof}

\begin{theorem}[Sharp lower bound for the singular fraction]
\label{thm:equal-charge-bound}
For every pairwise distinct Euclidean four-point configuration and
every integer $k\geq2$,
\begin{equation}
 \frac{\nu_{kkkk}^{\mathrm{s}}(\mathcal M_{0,4})}
      {G^{(0)}_{kkkk}}
 =\frac{S_k}{2I_k+S_k}
 \geq\frac3{k+1}.
 \label{eq:equal-charge-sharp-bound}
\end{equation}
At $k=2$ the fraction is identically one.  For $k\geq3$, equality
holds if and only if $A=B=C$.  The bound is attained by equidistant
Euclidean insertion points and is therefore sharp on the physical
configuration space.
\end{theorem}

\begin{proof}
The case $k=2$ follows from $I_2=0$.  Suppose $k\geq3$.
For $b,c\geq1$, weighted arithmetic--geometric mean gives
\[
 B^bC^c\leq\frac{b}{b+c}B^{b+c}
                  +\frac{c}{b+c}C^{b+c}.
\]
Multiply by $A^a$ and sum over positive triples with $a+b+c=k$.
At fixed $a$, the sum of $b/(b+c)$ over $b=1,\ldots,k-a-1$
equals $(k-a-1)/2$.  Hence
\[
 I_k\leq\frac12\sum_{a=1}^{k-2}(k-a-1)
              \bigl(A^aB^{k-a}+A^aC^{k-a}\bigr).
\]
Add the three inequalities obtained by retaining $A$, $B$, and $C$.
For each unordered variable pair, the coefficient of $U^rV^{k-r}$
on the right is
\[
 \frac{(k-r-1)+(r-1)}2=\frac{k-2}{2},
\]
where a missing endpoint term contributes zero.  Thus
$6I_k\leq(k-2)S_k$.  Rearranging gives
\eqref{eq:equal-charge-sharp-bound}.
All weights in the underlying arithmetic--geometric mean inequalities
are positive.  Equality in the three summed inequalities forces
$A=B=C$, and this condition also suffices.  A regular tetrahedron
embeds in $\mathbb R^4$ and has all $\Delta_{ij}$ equal, establishing
attainment within the stated configuration space.
\end{proof}

\begin{corollary}[The symmetric configuration]
\label{cor:equal-charge-symmetric}
If $A=B=C=T>0$, then
\begin{align}
 \nu_{kkkk}^{\mathrm{ac}}(\mathcal M_{0,4})
 &=k^2(k-1)(k-2)T^k,\\
 \nu_{kkkk}^{\mathrm{s}}(\mathcal M_{0,4})
 &=3k^2(k-1)T^k,\\
 G^{(0)}_{kkkk}&=k^2(k^2-1)T^k.
 \label{eq:equal-charge-symmetric-masses}
\end{align}
In particular, the $3333$ measure has absolutely continuous and
singular fractions $1/4$ and $3/4$ at equal distances.
\end{corollary}

\begin{proof}
There are $\binom{k-1}{2}$ positive triples with sum $k$ and
$3(k-1)$ pair monomials in $S_k$.
Substitute these counts into Theorem~\ref{thm:equal-charge-masses}.
\end{proof}

At every finite equal degree the singular component has positive mass.
Retaining the deficits in the arithmetic--geometric mean proof yields
a quantitative estimate of the channel asymmetry, while the exact
mass polynomials determine its large-degree behaviour.

\subsection{Stability of the sharp bound}

\begin{theorem}[Quantitative stability of the singular-mass bound]
\label{thm:equal-charge-stability}
Fix an integer $k\geq3$ and positive $A,B,C$.  Set
\[
 F_k(A,B,C)=\frac{S_k(A,B,C)}{2I_k(A,B,C)+S_k(A,B,C)},
 \qquad c_k=\frac{k(k-2)}{24(k+1)},
\]
and define the scale-invariant quantities
\[
 L=\max\{\log A,\log B,\log C\}
       -\min\{\log A,\log B,\log C\},
\]
\[
 V=(\log A-\log B)^2+(\log A-\log C)^2
                         +(\log B-\log C)^2.
\]
Then
\begin{equation}
 F_k(A,B,C)-\frac3{k+1}\geq c_k e^{-kL}V.
 \label{eq:equal-charge-global-stability}
\end{equation}
Consequently, on every region $\max(A,B,C)/\min(A,B,C)\leq R$,
\begin{equation}
 V\leq \frac{24(k+1)}{k(k-2)}R^k
       \left(F_k(A,B,C)-\frac3{k+1}\right).
 \label{eq:equal-charge-near-equality}
\end{equation}
Moreover, for fixed $k$ and $u_1+u_2+u_3=0$,
\begin{equation}
 F_k(e^{u_1},e^{u_2},e^{u_3})
 =\frac3{k+1}+c_k\sum_{i<j}(u_i-u_j)^2
                    +O_k(\|u\|^3),\qquad u\to0.
 \label{eq:equal-charge-local-stability}
\end{equation}
Thus the coefficient $c_k$ in the quadratic behaviour at the symmetric
configuration is exact.
\end{theorem}

\begin{proof}
For positive integers $a,b,c$ with $a+b+c=k$, write
\[
 R_A(a,b,c)=A^a\left[
 \frac{b}{b+c}B^{b+c}+\frac{c}{b+c}C^{b+c}-B^bC^c
 \right],
\]
and define $R_B,R_C$ by retaining $B^b,C^c$, respectively.  The
coefficient count in the proof of Theorem~\ref{thm:equal-charge-bound}
is the exact identity
\begin{equation}
 D_k:=(k-2)S_k-6I_k
 =2\sum_{\substack{a,b,c\geq1\\a+b+c=k}}
     \bigl(R_A(a,b,c)+R_B(a,b,c)+R_C(a,b,c)\bigr).
 \label{eq:equal-charge-deficit-identity}
\end{equation}

Let $x,y\in\mathbb R$ and $0<\theta<1$.  Since the second
derivative of $e^s$ is at least $e^{\min(x,y)}$ on the interval
joining $x$ and $y$, the elementary strong-convexity form of Jensen's
inequality gives
\[
 \theta e^x+(1-\theta)e^y-e^{\theta x+(1-\theta)y}
 \geq\frac12\theta(1-\theta)e^{\min(x,y)}(x-y)^2.
\]
Take $x=(b+c)\log B$, $y=(b+c)\log C$, and
$\theta=b/(b+c)$.  If $m=\min(A,B,C)$, then
\[
 R_A(a,b,c)\geq
 \frac{bc}{2}A^a\min(B,C)^{b+c}(\log B-\log C)^2
 \geq\frac{bc}{2}m^k(\log B-\log C)^2.
\]
The elementary sum
\[
 \sum_{\substack{a,b,c\geq1\\a+b+c=k}}bc=\binom{k+1}{4}
\]
follows by taking the coefficient of $z^k$ in
$z^3(1-z)^{-5}$.  Applying the same estimate to $R_B$ and $R_C$
in \eqref{eq:equal-charge-deficit-identity} yields
\[
 D_k\geq m^k\binom{k+1}{4}V.
\]
If $M_*=\max(A,B,C)$, the polynomial $2I_k+S_k$ has
$k^2-1$ monomials counted with multiplicity, all of degree $k$.
Therefore
\[
 2I_k+S_k\leq(k^2-1)M_*^k.
\]
Now use
\[
 F_k-\frac3{k+1}=\frac{D_k}{(k+1)(2I_k+S_k)},
 \qquad (m/M_*)^k=e^{-kL},
\]
and simplify the binomial coefficient to obtain
\eqref{eq:equal-charge-global-stability}.  The next assertion is
its immediate rearrangement.

For the local expansion, each retained-variable deficit satisfies
\[
 R_A(a,b,c)
 =\frac{bc}{2}(u_2-u_3)^2+O_k(\|u\|^3)
\]
when $(A,B,C)=(e^{u_1},e^{u_2},e^{u_3})$.
Thus $D_k=\binom{k+1}{4}\sum_{i<j}(u_i-u_j)^2
+O_k(\|u\|^3)$, while $2I_k+S_k=k^2-1+O_k(\|u\|)$.
Division gives \eqref{eq:equal-charge-local-stability}.
\end{proof}

\subsection{Large degree and fixed propagator ratios}

The sharp lower bound tends to zero as the common degree grows.
The actual singular fraction has a different limit at every fixed
configuration with unequal channel monomials.

\begin{theorem}[The large-degree singular fraction]
\label{thm:equal-charge-large-degree}
Fix $A,B,C>0$ and relabel the channel variables so that
$A=\max(A,B,C)$.  Then
\begin{equation}
 \lim_{k\to\infty}F_k(A,B,C)
 =1-\frac{2BC}{A(B+C)}.
 \label{eq:equal-charge-large-degree-limit}
\end{equation}
The limit is positive unless $A=B=C$.  If $A>\max(B,C)$ and
$\rho=\max(B,C)/A<1$, the error is $O_{A,B,C}(k\rho^k)$.
If $A=B>C$, the error is $O_{A,B,C}(k^{-1})$.
If all three are equal, $F_k=3/(k+1)$ exactly.
\end{theorem}

\begin{proof}
Homogeneity allows division of all three variables by $A$.
First suppose that $b=B/A<1$ and $c=C/A<1$.  Then
\[
 \frac{I_k}{A^k}
 =\sum_{\substack{r,s\geq1\\r+s\leq k-1}}b^rc^s
 \longrightarrow\frac{bc}{(1-b)(1-c)},
\]
while
\[
 \frac{S_k}{A^k}
 =\sum_{j=1}^{k-1}b^j+\sum_{j=1}^{k-1}c^j
       +\sum_{j=1}^{k-1}b^jc^{k-j}
 \longrightarrow\frac{b+c-2bc}{(1-b)(1-c)}.
\]
The omitted part of the first sum is bounded by
$\sum_{q\geq k}(q-1)\rho^q=O_\rho(k\rho^k)$.
The last sum in the second display is at most $(k-1)\rho^k$,
and its two geometric tails satisfy the same error bound.
The limiting denominator $(2I_k+S_k)/A^k$ is
$(b+c)/[(1-b)(1-c)]>0$.  Taking the quotient gives both
\eqref{eq:equal-charge-large-degree-limit} and the stated error.

If $A=B>C$, put $c=C/A<1$.  Directly,
\[
 \frac{I_k}{A^k}
 =\sum_{j=1}^{k-2}(k-j-1)c^j
 =\frac{kc}{1-c}+O_c(1),
 \qquad
 \frac{S_k}{A^k}=k-1+2\sum_{j=1}^{k-1}c^j=k+O_c(1).
\]
The quotient tends to $(1-c)/(1+c)$ with error $O_c(k^{-1})$,
which is the same expression as
\eqref{eq:equal-charge-large-degree-limit}.  The remaining tied case
is the symmetric formula in Corollary~\ref{cor:equal-charge-symmetric}.
Finally,
\[
 A(B+C)-2BC=B(A-C)+C(A-B)
\]
is positive unless all three variables are equal.
\end{proof}

The constants in these error estimates depend on the fixed propagator
ratios.  The following simultaneous limit describes a neighbourhood
of the symmetric configuration where those estimates are not uniform.

\begin{proposition}[A simultaneous limit near the symmetric configuration]
\label{prop:equal-charge-transition}
For fixed $u=(u_1,u_2,u_3)\in\mathbb R^3$, set
$A_k=e^{u_1/k}$, $B_k=e^{u_2/k}$, and $C_k=e^{u_3/k}$.  Define
\begin{align}
 \mathcal I(u)
 &=\int_{\substack{a,b>0\\a+b<1}}
       e^{u_1a+u_2b+u_3(1-a-b)}\,da\,db,\notag\\
 \mathcal S(u)
 &=\sum_{1\leq i<j\leq3}\int_0^1
       e^{s u_i+(1-s)u_j}\,ds.
 \label{eq:equal-charge-continuum-sums}
\end{align}
Then
\begin{equation}
 kF_k(A_k,B_k,C_k)
   =\mathcal R(u)+O_K(k^{-1}),
 \qquad \mathcal R(u)=\frac{\mathcal S(u)}{2\mathcal I(u)},
 \label{eq:equal-charge-transition}
\end{equation}
uniformly for $u$ in any compact set $K\subset\mathbb R^3$.
If $L_u=\max_i u_i-\min_i u_i$, then
\begin{equation}
 \mathcal R(u)-3
 \geq\frac{e^{-L_u}}{24}\sum_{i<j}(u_i-u_j)^2.
 \label{eq:equal-charge-transition-stability}
\end{equation}
In particular, $\mathcal R(u)=3$ exactly when $u_1=u_2=u_3$.
\end{proposition}

\begin{proof}
The positive composition sum defining $I_k$ is a Riemann sum on
the triangle, and the three sums defining $S_k$ are Riemann sums
on its three edges.  Since the exponential integrands and their first
derivatives are uniformly bounded for $u\in K$,
\[
 k^{-2}I_k(A_k,B_k,C_k)=\mathcal I(u)+O_K(k^{-1}),
 \qquad
 k^{-1}S_k(A_k,B_k,C_k)=\mathcal S(u)+O_K(k^{-1}).
\]
The triangle integral has a uniform positive lower bound on $K$,
so division gives \eqref{eq:equal-charge-transition}.
For these variables, $L=L_u/k$ and
$V=k^{-2}\sum_{i<j}(u_i-u_j)^2$.
Multiply \eqref{eq:equal-charge-global-stability} by $k$ and let
$k\to\infty$, using $c_k/k\to1/24$, to obtain
\eqref{eq:equal-charge-transition-stability}.
For equal $u_i$, the two integrals are $e^{u_1}/2$ and
$3e^{u_1}$, proving the equality assertion.
\end{proof}

\section{Exact four-point measures}
\label{sec:sa-four-point}

We use labelled punctures
\[
 (z_1,z_2,z_3,z_4)=(0,1,\eta,\infty).
\]
The field-theory skeleton is denoted by $\Gamma$; its ribbon dual
$\Gamma^\vee$ is the critical graph of the Strebel differential.  Thus
the vertices of $\Gamma$ label the faces of $\Gamma^\vee$.  On a fixed
labelled ribbon cell, the source measure is
\begin{equation}
 d\mu_{\Gamma,\mathbf m}
 =C_\Gamma\prod_{e\in E(\Gamma)}
 \frac{\ell_e^{m_e-1}}{\Gamma(m_e)}e^{-\lambda_e\ell_e}\,d\ell_e,
 \qquad \lambda_e>0,\quad m_e>0.
 \label{eq:sa-source}
\end{equation}
In the free scalar application $m_e$ are positive integers and
$\lambda_e=|x_{s(e)}-x_{t(e)}|^2/4$.  The coefficient $C_\Gamma$ is the
coefficient of this single labelled ribbon cell; it includes no further
sum over its mirror image.  The statements below also hold for arbitrary
positive real shapes.  Put $M=\sum_e m_e$.

Let $f_\Gamma$ be the map from positive edge lengths to the cross ratio,
obtained by the Strebel correspondence followed by forgetting the
perimeters.  We compute
\[
 \nu_{\Gamma,\mathbf m}=(f_\Gamma)_*\mu_{\Gamma,\mathbf m}.
\]
All these are finite positive measures, with total mass
\begin{equation}
 \nu_{\Gamma,\mathbf m}(\mathcal M_{0,4})
 =C_\Gamma\prod_e\lambda_e^{-m_e}.
 \label{eq:sa-total-mass}
\end{equation}
In particular, all subsequent integrations and changes of order can be
justified first for nonnegative test functions and then by linearity.

\subsection{The square cell and its exact parameter domain}
\label{subsec:sa-square}

Let $\Gamma$ be the cycle $1-2-3-4-1$, with positive edge lengths
\[
 a=\ell_{12},\qquad b=\ell_{23},\qquad
 c=\ell_{34},\qquad d=\ell_{14}.
\]
Its perimeters satisfy
\begin{equation}
 p_1=a+d,\quad p_2=a+b,\quad p_3=b+c,\quad p_4=c+d,
 \qquad p_1+p_3=p_2+p_4.
 \label{eq:sa-square-perimeters}
\end{equation}
The square-root form and real support were derived in
\cite[Appendix~B, equations (B.1)--(B.3)]
{AharonyDavidGopakumarKomargodskiRazamat}.  The cross ratio in that
reference is $\eta_{\rm ref}=1/t\in(0,1)$: the change
$z_{\rm ref}=w/t$ puts the punctures at $(0,1,1/t,\infty)$ with
perimeters $(p_1,p_3,p_2,p_4)$ in that order.  We give the length
coordinates and measure factors in the convention $t>1$.

\begin{proposition}[Square coordinates]
\label{prop:sa-square-coordinates}
The cross ratio of the square cell is real and belongs to $(1,\infty)$.
For positive perimeters satisfying
$p_1+p_3=p_2+p_4$, write $t=\eta$ and
\begin{equation}
 \mathcal D(t,p)=
 [p_1+p_3+(p_1-p_2)t]^2-4p_1p_4t.
 \label{eq:sa-square-discriminant}
\end{equation}
The admissible domain is precisely
\begin{equation}
 t>1,\qquad \mathcal D(t,p)<0.
 \label{eq:sa-square-domain}
\end{equation}
On this domain the Strebel differential is
\begin{equation}
 q=-\frac1{4\pi^2}
 \left(\frac{p_1}{w}-\frac{p_2}{w-1}
                    +\frac{p_3}{w-t}\right)^2dw^2.
 \label{eq:sa-square-q}
\end{equation}
Let
\[
 \zeta_+=
 \frac{p_1+p_3+(p_1-p_2)t+i\sqrt{-\mathcal D(t,p)}}{2p_4},
\]
and set
\[
 \theta_0=\arg\zeta_+,\qquad
 \theta_1=\arg(\zeta_+-1),\qquad
 \theta_t=\arg(\zeta_+-t),
\]
where each argument is taken in $(0,\pi)$.  Then
\begin{align}
 a&=\frac{p_1\theta_0-p_2\theta_1+p_3\theta_t}{\pi}
       +p_2-p_3,\label{eq:sa-square-a}\\
 b&=p_2-a,\qquad c=p_3-p_2+a,\qquad d=p_1-a.
 \label{eq:sa-square-other-lengths}
\end{align}
At fixed $p_1,p_2,p_3$, with $p_4=p_1+p_3-p_2$, one has
\begin{equation}
 \frac{\partial a}{\partial t}
 =\frac{\sqrt{-\mathcal D(t,p)}}{2\pi t(t-1)}>0.
 \label{eq:sa-square-jacobian}
\end{equation}
These formulas give a real-analytic bijection between the positive
length cone and the domain in \eqref{eq:sa-square-domain} together with
the perimeter relation.
\end{proposition}

\begin{proof}
The cycle has a reflection fixing its four labelled vertices and
exchanging its two faces.  Under the naturality of the Strebel
construction, this reflection becomes an antiholomorphic involution
fixing the punctures and exchanging the two zeros.  After fixing the
three labelled punctures at $0,1,\infty$, the involution is complex
conjugation.  The cyclic order $1,2,3,4$ of the punctures on its fixed
circle gives $t>1$.  The two critical points are nonreal conjugates.

The dual critical graph has two vertices of valence four.  Hence $q$ has
two zeros of order two and is the negative of the square of a rational
one-form with real residues.  The bipartition $\{1,3\}\sqcup\{2,4\}$
fixes the alternating residue signs.  The residue theorem and the
perimeters give \eqref{eq:sa-square-q}.  The numerator of its square
root is
\[
 p_4w^2-[p_1+p_3+(p_1-p_2)t]w+p_1t,
\]
whose roots are $\zeta_+$ and $\zeta_-:=\overline{\zeta_+}$.
Consequently its discriminant is negative.

Integrate the square root along the edge crossing the interval $(0,1)$.
Using the primitive
\[
 p_1\log w-p_2\log(w-1)+p_3\log(w-t)
\]
and continuing its logarithms along this edge gives
\eqref{eq:sa-square-a}.  The other lengths then follow from the
perimeters.  The integral endpoints contribute nothing when
differentiating in $t$, since the one-form vanishes there.  Thus, with
the orientation making $a$ positive,
\[
 \frac{\partial a}{\partial t}
 =\frac{p_3\Im\zeta_+}{\pi|\zeta_+-t|^2}.
\]
Evaluation of the quadratic numerator at $w=t$ gives
\[
 |\zeta_+-t|^2=\frac{p_3t(t-1)}{p_4},\qquad
 \Im\zeta_+=\frac{\sqrt{-\mathcal D}}{2p_4},
\]
which proves \eqref{eq:sa-square-jacobian}.

For completeness, the domain and branches can also be checked without
solving any trajectory equation.  Put $r=p_1+p_3$.  At fixed perimeters,
the positive square lengths are parametrized by
\[
 \max(0,p_2-p_3)<a<\min(p_1,p_2).
\]
The discriminant condition is the interval $t_-<t<t_+$, where
\begin{equation}
 t_- =\frac{r^2}{(\sqrt{p_1p_4}+\sqrt{p_2p_3})^2},\qquad
 t_+ =\frac{r^2}{(\sqrt{p_1p_4}-\sqrt{p_2p_3})^2};
 \label{eq:sa-square-endpoints}
\end{equation}
the second endpoint is interpreted as $+\infty$ when its denominator
vanishes.  Cauchy--Schwarz gives $t_-\geq1$.  The argument formula has
the endpoint limits
\[
 a(t_-)=\max(0,p_2-p_3),\qquad
 a(t_+)=\min(p_1,p_2).
\]
They follow by letting the conjugate critical points merge on the real
axis and taking the arguments from the upper half-plane.  At the lower
endpoint the vanishing edge is $a$ if $p_2\leq p_3$, and $c$ otherwise;
at the upper endpoint it is $d$ if $p_1\leq p_2$, and $b$ otherwise.
Equalities give the simultaneous collapses, including $t_-=1$ and
$t_+=\infty$.  Together with \eqref{eq:sa-square-jacobian}, these limits
show that \eqref{eq:sa-square-a} parametrizes the entire positive
length interval.  Conversely, start from any admissible $(t,p)$ and
compute these positive lengths.  Strebel existence gives a marked
surface with some $(t',p)$ and these lengths.  The necessity already
proved implies $a(t',p)=a(t,p)$; strict monotonicity forces $t'=t$.
The residues and the square form then identify its differential with
\eqref{eq:sa-square-q}.  This proves the converse and the asserted
bijection without assuming that an arbitrary square differential is
already Strebel.
\end{proof}

\begin{corollary}[A normalized delta formula]
\label{cor:sa-square-delta}
Let
\[
 \rho(a,b,c,d)=C_\Gamma\prod_{e\in\{a,b,c,d\}}
  \frac{\ell_e^{m_e-1}}{\Gamma(m_e)}e^{-\lambda_e\ell_e}.
\]
On the ambient coordinates $(\eta,p_1,p_2,p_3,p_4)$, the decorated
pushforward measure is
\begin{align}
 d\mathcal W_\square
 ={}&\mathbf1_{\{\Re\eta>1,\ \mathcal D(\Re\eta,p)<0\}}
 \rho(a,b,c,d)
 \frac{\sqrt{-\mathcal D(\Re\eta,p)}}
      {2\pi\Re\eta(\Re\eta-1)}\notag\\
 &\quad\times\delta(\Im\eta)
 \delta(p_1+p_3-p_2-p_4)
 \,d^2\eta\,dp_1dp_2dp_3dp_4.
 \label{eq:sa-square-ambient-measure}
\end{align}
In particular, the forgetful map of this cell has rank exactly one at
every point.
\end{corollary}

\begin{proof}
The absolute Jacobian from $(p_1,p_2,p_3,a)$ to $(a,b,c,d)$ is one.
Now use \eqref{eq:sa-square-jacobian}.  The two delta functions in
\eqref{eq:sa-square-ambient-measure} eliminate $\Im\eta$ and $p_4$
with unit derivative, so their elimination contributes no additional Jacobian factor.  The
strict positivity of $\partial a/\partial t$ proves the rank statement.
\end{proof}

\subsection{The square marginal and a uniform cross-ratio law}

We integrate the common scale and express the remaining perimeter
integral over a fixed disk.
For $t>1$ and $X^2+Y^2<1$, put
\begin{equation}
 u=\frac{1+\sqrt{(t-1)/t}\,X+Y/\sqrt t}{2},\qquad
 v=\frac{1+\sqrt{(t-1)/t}\,X-Y/\sqrt t}{2}.
 \label{eq:sa-square-disk}
\end{equation}
Use Proposition~\ref{prop:sa-square-coordinates} with normalized
perimeters
\[
 (p_1,p_2,p_3,p_4)=(u,v,1-u,1-v)
\]
to define normalized lengths
\[
 (L_a,L_b,L_c,L_d),\qquad \sum_e L_e=1.
\]
They are strictly positive on the open disk.  Define
\[
 \Lambda(t,X,Y)=\sum_e\lambda_e L_e(t,X,Y).
\]

\begin{theorem}[Square marginal]
\label{thm:sa-square-marginal}
The square contribution on $\mathcal M_{0,4}$ is
\begin{equation}
 d\nu_\square(\eta)
 =\mathbf1_{\{\Re\eta>1\}}H_\square(\Re\eta)
 \delta(\Im\eta)\,d^2\eta,
 \label{eq:sa-square-marginal}
\end{equation}
where
\begin{equation}
 H_\square(t)=
 \frac{C_\Gamma\Gamma(M)}{4\pi t^2\prod_e\Gamma(m_e)}
 \int_{X^2+Y^2<1}
 \frac{\sqrt{1-X^2-Y^2}\,
             \prod_e L_e(t,X,Y)^{m_e-1}}
      {\Lambda(t,X,Y)^M}\,dX\,dY.
 \label{eq:sa-square-fixed-disk}
\end{equation}
For all positive real shapes this integral is finite and strictly
positive at every $t>1$.  It is jointly smooth in $t$, the shapes,
and the rates, as proved in
Proposition~\ref{prop:square-positive-shape-regularity} below.

If every $m_e=1$ and all rates equal $\lambda$, then
\begin{equation}
 H_\square(t)=C_\Gamma\lambda^{-4}t^{-2},\qquad t>1.
 \label{eq:sa-square-uniform-law}
\end{equation}
Consequently, under the normalized source measure, $\eta^{-1}$ is
uniform on $(0,1)$.  It is independent of $(X,Y)$, which has density
\begin{equation}
 \frac{3}{2\pi}\sqrt{1-X^2-Y^2}
 \mathbf1_{\{X^2+Y^2<1\}}.
 \label{eq:sa-square-disk-law}
\end{equation}
\end{theorem}

\begin{proof}
Put $r=a+b+c+d$, and write
\[
 p_1=ru,\quad p_2=rv,\quad p_3=r(1-u),\quad p_4=r(1-v).
\]
The discriminant divided by $r^2$ is
\begin{align*}
 \Delta(t,u,v)
 &=[1+(u-v)t]^2-4u(1-v)t\\
 &=1-t+t(u+v-1)^2+t(t-1)(u-v)^2.
\end{align*}
Thus $\Delta<0$ is the ellipse
\[
 \frac{t}{t-1}(u+v-1)^2+t(u-v)^2<1.
\]
This ellipse lies in $0<u,v<1$, with its boundary tangent to the four
sides.  Formula \eqref{eq:sa-square-disk} maps the open unit disk onto
it, and
\[
 \Delta=-(t-1)(1-X^2-Y^2),\qquad
 du\,dv=\frac{\sqrt{t-1}}{2t}\,dX\,dY.
\]
The source volume element is
\begin{align*}
 da\,db\,dc\,dd
 &=r^3\frac{\sqrt{-\Delta(t,u,v)}}{2\pi t(t-1)}
       \,dr\,dt\,du\,dv\\
 &=\frac{r^3}{4\pi t^2}\sqrt{1-X^2-Y^2}
       \,dr\,dt\,dX\,dY.
\end{align*}
Substitution of $\ell_e=rL_e$ into \eqref{eq:sa-source} leaves the
radial integral
\[
 \int_0^\infty r^{M-1}e^{-r\Lambda}\,dr
 =\frac{\Gamma(M)}{\Lambda^M},
\]
proving \eqref{eq:sa-square-fixed-disk} as an identity of finite
measures by nonnegative integration.  For shapes at least one,
the integrand is bounded by a constant times
$\sqrt{1-X^2-Y^2}$ because $0<L_e<1$ and
$\Lambda\geq\min_e\lambda_e>0$.  Pointwise finiteness for every
positive shape and joint regularity are established in
Proposition~\ref{prop:square-positive-shape-regularity}.

For unit shapes and a common rate, $M=4$, $\Lambda=\lambda$, and
\[
 \int_{X^2+Y^2<1}\sqrt{1-X^2-Y^2}\,dX\,dY=\frac{2\pi}{3}.
\]
Equation \eqref{eq:sa-square-uniform-law} follows.  Since
$dt/t^2=-d(1/t)$, normalization gives the uniform law and the product
factorization with \eqref{eq:sa-square-disk-law}.
\end{proof}

\begin{proposition}[Interior regularity for every positive shape]
\label{prop:square-positive-shape-regularity}
For arbitrary $m_e>0$ and $\lambda_e>0$, the square marginal
$H_\square(t)$ is finite and strictly positive for every $t>1$.
It is jointly $C^\infty$ in $t$, the shapes, and the rates on this
open parameter domain.  If $m_e\geq1$ for all four edges and
$\lambda_{\min}=\min_e\lambda_e$, then
\begin{equation}
 0<H_\square(t)\leq
 \frac{C_\Gamma\Gamma(M)}
      {6\,\prod_e\Gamma(m_e)\,\lambda_{\min}^{M}}\,t^{-2},
 \qquad t>1.
 \label{eq:square-uniform-tail-bound}
\end{equation}
\end{proposition}

\begin{proof}
Use the upper critical point $\zeta=x+iy$, $y>0$, as a coordinate
on the perimeter fibre at fixed $t$.  Put
\[
 F=(x-1)^2+y^2+t-1.
\]
The residue formulas for a square root with numerator
$(w-\zeta)(w-\overline\zeta)$ give the normalized perimeters
\begin{equation}
 u=\frac{(t-1)(x^2+y^2)}{tF},\qquad
 v=\frac{(x-1)^2+y^2}{F},\qquad
 p_3=1-u,\qquad p_4=\frac{t-1}{F}=1-v.
 \label{eq:square-critical-root-perimeters}
\end{equation}
These formulas identify the upper half-plane with the interior of the
ellipse in the square-marginal proof.  Direct differentiation gives
\[
 \left|\frac{\partial(u,v)}{\partial(x,y)}\right|
 =\frac{4y(t-1)^2}{tF^3},\qquad
 \Delta(t,u,v)=-\frac{4y^2(t-1)^2}{F^2}.
\]
Consequently the same marginal has the representation
\begin{equation}
 H_\square(t)
 =\frac{4C_\Gamma\Gamma(M)(t-1)^2}
       {\pi t^2\prod_e\Gamma(m_e)}
 \int_{y>0}\frac{y^2}{F^4}
       \frac{\prod_eL_e(t,x,y)^{m_e-1}}
            {(\sum_e\lambda_eL_e(t,x,y))^M}\,dx\,dy.
 \label{eq:square-critical-root-marginal}
\end{equation}
Here the $L_e$ are the normalized lengths obtained from the argument
formulas using \eqref{eq:square-critical-root-perimeters}.

We check every boundary of this fibre.  Work uniformly with $t$ in a
compact subinterval of $(1,\infty)$.  At a real boundary point away
from $0,1,t,\infty$, exactly one length vanishes.  It has the form
\[
 L_e=y^3 A_e(t,x,y^2),\qquad A_e(t,x,0)>0,
\]
with $A_e$ real analytic, while the other three lengths stay positive.
Indeed, a short path between $x-iy$ and $x+iy$ crosses no pole and its
period equals the vanishing edge length.  The numerator on the
vertical path $w=x+is$ is $y^2-s^2$.  Integrating it from $-y$ to $y$
gives the nonzero leading coefficient
\[
 A_e(t,x,0)=
 \frac{2(t-1)}
 {3\pi F(t,x,0)\,|x(x-1)(x-t)|}.
\]
Thus the local integrable power in \eqref{eq:square-critical-root-marginal}
is $y^{3m_e-1}$.

At the corner $\zeta=0$, write
$\zeta=\varrho e^{i\theta}$ with $0\leq\theta\leq\pi$ and define
\[
 h(\theta)=\frac{\theta-\sin\theta\cos\theta}{\pi}.
\]
The adjacent lengths factor as
\begin{equation}
 L_a=\varrho^2 h(\theta) A(t,\varrho,\theta),\qquad
 L_d=\varrho^2[1-h(\theta)]D(t,\varrho,\theta),
 \label{eq:square-corner-factorization}
\end{equation}
where $A,D$ extend smoothly to the closed corner and are strictly
positive there after the neighbourhood is reduced.  More precisely,
$A(t,0,\theta)=D(t,0,\theta)=(t-1)/t^2$.
To see the factorization, expand the logarithms at the other two
finite poles in the argument formula.  After the constant and linear
terms cancel, the normalized length satisfies
\begin{equation*}
 L_a=\frac{t-1}{t^2}\varrho^2h(\theta)+O(\varrho^3)\,.
\end{equation*}
The quotient $L_a/\varrho^2$ is analytic in $(t,\varrho,\theta)$.
Its $\theta$ derivatives of orders zero, one, and two vanish at
$\theta=0$ for every positive $\varrho$, by the short-period
calculation, and hence also at $\varrho=0$ by continuity.
The same statement holds for the quotient for $d$ at $\theta=\pi$.
Hadamard's division lemma first factors $\theta^3$ and
$(\pi-\theta)^3$ jointly in all parameters.  Since $h/\theta^3$
and $(1-h)/(\pi-\theta)^3$ are smooth and positive at their
respective endpoints, division by $h$ and $1-h$ extends smoothly.
The displayed positive limits
and compactness give the asserted positive factors.  The other two
lengths tend to $1/t$ and $(t-1)/t$.

Since $y^2\,dx\,dy=\varrho^3\sin^2\theta\,d\varrho\,d\theta$,
the corner integrand is bounded by a constant times
\[
 \varrho^{2(m_a+m_d)-1}\sin^2\theta\,
 h(\theta)^{m_a-1}[1-h(\theta)]^{m_d-1}.
\]
The radial exponent is larger than $-1$.  The angular exponents are
$3m_a-1$ at $0$ and $3m_d-1$ at $\pi$, since
$h(\theta)\sim2\theta^3/(3\pi)$ and
$1-h(\theta)\sim2(\pi-\theta)^3/(3\pi)$.
They too are larger than $-1$.  Cyclic relabelling of the square
transports these estimates to the corners $1,t,\infty$; the associated
cross ratio is either $t$ or $t/(t-1)$, so compact parameter sets remain
compact.  This covers the compactified upper half-plane.

All the positive factors just used, and all their $t$ derivatives,
are bounded on the corresponding compact coordinate patches.
The rate denominator is bounded below by $\lambda_{\min}>0$.
On compact subsets of the positive shape domain, derivatives in the
shapes only insert powers of logarithms of the boundary variables,
which remain integrable against these powers.  A finite smooth
partition subordinate to the boundary patches therefore permits
differentiation of \eqref{eq:square-critical-root-marginal} to every
order under the integral.  This proves finiteness and the joint
$C^\infty$ assertion.  Positivity follows from the positive interior
integrand.

Finally, when $m_e\geq1$, the fixed-disk formula has
$\prod_eL_e^{m_e-1}\leq1$ and
$\sum_e\lambda_eL_e\geq\lambda_{\min}$.  Using
$\int_{X^2+Y^2<1}\sqrt{1-X^2-Y^2}\,dX\,dY=2\pi/3$
gives \eqref{eq:square-uniform-tail-bound}.
\end{proof}

For shapes at least one, let $K_\square$ denote the constant multiplying
$t^{-2}$ in \eqref{eq:square-uniform-tail-bound}.  The same estimate
gives the explicit tail and moment bounds
\begin{equation}
 \int_T^\infty H_\square(t)\,dt\leq\frac{K_\square}{T}
 \quad(T\geq1),\qquad
 \int_1^\infty t^sH_\square(t)\,dt
       \leq\frac{K_\square}{1-s}\quad(s<1).
 \label{eq:square-tail-moment-bounds}
\end{equation}
Both density and tail bounds are attained for unit shapes and a common
rate.

\begin{corollary}[The complete equal-distance $2222$ measure]
\label{cor:sa-global-2222}
For the normal-ordered operators
$\mathcal O_2=(2N^2)^{-1/2}:\!\operatorname{tr}\phi^2\!:$,
assume that all six spacetime squared distances equal $r_0^2>0$, and
put $\Delta_0=(4\pi^2r_0^2)^{-1}$.  The complete connected planar
four-point measure is
\begin{equation}
 d\nu_{2222}(\eta)
 =4\Delta_0^4\,\delta(\Im\eta)\,
 w(\Re\eta)\,d^2\eta,
 \label{eq:sa-global-2222}
\end{equation}
where
\begin{equation}
 w(t)=
 \begin{cases}
  (1-t)^{-2},&t<0,\\
  1,&0<t<1,\\
  t^{-2},&t>1.
 \end{cases}
 \qquad
 w(t)=\max\{1,|t|,|1-t|\}^{-2}.
 \label{eq:sa-global-2222-weight}
\end{equation}
The measure is invariant under the anharmonic group generated by
$\eta\mapsto1-\eta$ and $\eta\mapsto1/\eta$.  Its total mass is
$12\Delta_0^4$.
\end{corollary}

\begin{proof}
A connected graph on four vertices of degree two is one of the three
labelled four-cycles.  Each has $2^4=16$ labelled pairings.  The product
of the four operator factors contributes $1/\sqrt{2^4}=1/4$ after
extracting the planar power of $N$.  Thus each cycle has coefficient
$4$ multiplying its four propagators.

For the cycle $1-2-3-4-1$, Theorem~\ref{thm:sa-square-marginal} gives
the density $4\Delta_0^4t^{-2}$ on $(1,\infty)$.  The other two cycles
are its labelled images under $t\mapsto1/t$ and $t\mapsto1-t$.  The
corresponding pushforwards have densities $4\Delta_0^4$ on $(0,1)$ and
$4\Delta_0^4(1-t)^{-2}$ on $(-\infty,0)$.  This proves the formula.
Each interval has mass $4\Delta_0^4$.  Finally,
\[
 w(1-t)=w(t),\qquad \frac{w(1/t)}{t^2}=w(t)
\]
away from $0,1$.  These are exactly the change-of-variables identities
for invariance of the real-line measure.  Equivalently they prove
invariance of the distributional two-dimensional measure in
\eqref{eq:sa-global-2222}; they do not assert scalar invariance of its
coefficient separately from the delta function and the area element.
\end{proof}

\subsection{The two tree types}
\label{subsec:sa-trees}

For four labelled vertices a three-edge connected skeleton is either
a star or a path.  Their decorated cells have the same dimension, but
their projections have different ranks.

\begin{proposition}[The star is absolutely continuous]
\label{prop:sa-star}
Consider the star with centre $4$ and edges $14,24,34$.  Write its
normalized lengths as $a,b,c>0$, $a+b+c=1$.  Its two ribbon orientations
give
\begin{equation}
 \eta_\pm=
 \frac{a-bc\ \pm\ 2i\sqrt{abc}}{(a+b)^2}.
 \label{eq:sa-star-forward}
\end{equation}
Each orientation maps the open length simplex real-analytically and
bijectively onto the corresponding open half-plane.  In particular,
the forgetful map has rank two everywhere.  If
\[
 R=|\eta|,\quad S=|1-\eta|,\quad T=1+R+S,
\]
the inverse coordinates are
\begin{equation}
 a=\frac{1+R-S}{T},\qquad
 b=\frac{1-R+S}{T},\qquad
 c=\frac{R+S-1}{T},
 \label{eq:sa-star-inverse}
\end{equation}
and their Jacobian is
\begin{equation}
 \left|\det\frac{\partial(a,b)}{\partial(\Re\eta,\Im\eta)}\right|
 =\frac{4|\Im\eta|}{RS T^3}.
 \label{eq:sa-star-jacobian}
\end{equation}
For one ribbon orientation the marginal density is
\begin{equation}
 \frac{d\nu_Y}{d^2\eta}
 =\frac{C_\Gamma\Gamma(M)}{\prod_{j=1}^3\Gamma(m_j)}
 \frac{4|\Im\eta|}{RS T^3}
 \frac{a^{m_1-1}b^{m_2-1}c^{m_3-1}}
      {(\lambda_1a+\lambda_2b+\lambda_3c)^M},
 \label{eq:sa-star-marginal}
\end{equation}
on its half-plane, and zero on the other half-plane.
\end{proposition}

\begin{proof}
The dual graph has one vertex of valence six, so its differential has
one zero of order four.  For the star the three finite residues have
the same sign.  Therefore
\[
 q=-\frac{r^2}{4\pi^2}
 \left(\frac a w+\frac b{w-1}+\frac c{w-\eta}\right)^2dw^2,
 \qquad r>0.
\]
Its quadratic numerator has a double root exactly when
\[
 [(a+c)+(a+b)\eta]^2=4a\eta.
\]
Solving gives \eqref{eq:sa-star-forward}.  Directly,
$|\eta|=(a+c)/(a+b)$ and $|1-\eta|=(b+c)/(a+b)$, which yield
\eqref{eq:sa-star-inverse}.  Strict triangle inequalities make its
three entries positive for $\Im\eta\ne0$.  These formulas prove the
bijection.  Differentiating first with respect to $R,S$ gives the
Jacobian $-4/T^3$, while
\[
 \det\frac{\partial(R,S)}{\partial(\Re\eta,\Im\eta)}
 =\frac{\Im\eta}{RS}.
\]
This proves \eqref{eq:sa-star-jacobian}.  Finally, write the three
unnormalized edge lengths as $r(a,b,c)$, whose volume element is
$r^2\,dr\,da\,db$, and integrate $r$ as in the square case.
\end{proof}

The star change of variables and its ordinary worldsheet density are
already central to \cite{DavidGopakumar}.  The proposition is included
to distinguish the rank-two tree from the rank-one tree and to fix all
measure normalizations in a common convention.

\begin{proposition}[The path is supported on a real interval]
\label{prop:sa-path}
Let $\Gamma$ be the path $1-2-3-4$ with lengths
$a=\ell_{12}$, $b=\ell_{23}$, $c=\ell_{34}$.  This is the three-edge
$\Pi$ diagram.  Its cross ratio is
\begin{equation}
 \eta=\frac{\bigl(\sqrt{ac}+\sqrt{(a+b)(b+c)}\bigr)^2}{b^2}>1.
 \label{eq:sa-path-cross-ratio}
\end{equation}
Writing $a/b=\sinh^2u$, $c/b=\sinh^2v$, one obtains
\begin{equation}
 \eta=\cosh^2(u+v),\qquad u,v>0.
 \label{eq:sa-path-hyperbolic}
\end{equation}
Thus the forgetful map has rank exactly one everywhere and its image
is $(1,\infty)$.
\end{proposition}

\begin{proof}
The path has perimeters
\[
 (p_1,p_2,p_3,p_4)=(a,a+b,b+c,c).
\]
It is the $d=0$ boundary of the square cell.  All four perimeters remain
positive; in the dual graph this is the contraction of an edge between
the two distinct vertices.  The two zeros therefore merge at the
upper endpoint in \eqref{eq:sa-square-endpoints}.  Substitution of
these perimeters gives \eqref{eq:sa-path-cross-ratio}.  Equivalently,
one can impose a quadruple zero on \eqref{eq:sa-square-q} and select
the branch with the missing $14$ edge.  The other quadratic root is a
different path cell and is not included.  Formula
\eqref{eq:sa-path-hyperbolic} follows from the addition law for
$\cosh$.  Its derivative in either $u$ or $v$ is
$\sinh(2(u+v))>0$, proving the rank and range statements.
\end{proof}

\begin{theorem}[Path marginal and endpoint exponents]
\label{thm:sa-path-marginal}
Write the shapes and rates on $12,23,34$ as $m_1,m_2,m_3$ and
$\lambda_1,\lambda_2,\lambda_3$.  Put $M=m_1+m_2+m_3$ and
$w=\operatorname{arcosh}\sqrt t$.  Then
\begin{equation}
 d\nu_\Pi(\eta)
 =\mathbf1_{\{\Re\eta>1\}}H_\Pi(\Re\eta)
 \delta(\Im\eta)\,d^2\eta,
 \label{eq:sa-path-marginal}
\end{equation}
where the following is a one-dimensional integral:
\begin{align}
 H_\Pi(t)
 ={}&\frac{C_\Gamma\Gamma(M)}
 {2\sqrt{t(t-1)}\prod_{j=1}^3\Gamma(m_j)}
 \notag\\
 &\quad\times
 \int_0^w
 \frac{\sinh(2u)\sinh(2(w-u))
       \sinh^{2m_1-2}u\,\sinh^{2m_3-2}(w-u)}
      {[\lambda_1\sinh^2u+\lambda_2+
                         \lambda_3\sinh^2(w-u)]^M}\,du.
 \label{eq:sa-path-one-dimensional}
\end{align}
For every positive real shape this is positive and finite for $t>1$.
Its two endpoint asymptotics are
\begin{align}
 H_\Pi(t)
 &\sim
 \frac{2C_\Gamma\Gamma(M)\,\mathrm B(2m_1,2m_3)}
 {\Gamma(m_1)\Gamma(m_2)\Gamma(m_3)\lambda_2^M}
 (t-1)^{m_1+m_3-1},
 &&t\downarrow1,\label{eq:sa-path-left-asymptotic}\\
 H_\Pi(t)
 &\sim
 \frac{C_\Gamma 2^{m_2-1}
 \Gamma(m_1+m_2/2)\Gamma(m_3+m_2/2)}
 {\Gamma(m_1)\Gamma(m_2)\Gamma(m_3)
  \lambda_1^{m_1+m_2/2}\lambda_3^{m_3+m_2/2}}
 t^{-1-m_2/2},
 &&t\to\infty.\label{eq:sa-path-right-asymptotic}
\end{align}
If $m_1=m_2=m_3=1$ and all rates equal $\lambda$, then
\begin{equation}
 H_\Pi(t)=\frac{C_\Gamma}{2\lambda^3t^2}
 \left[1+\frac{t-2}{\sqrt{t-1}}
                   \arctan\sqrt{t-1}\right],\qquad t>1.
 \label{eq:sa-path-closed-form}
\end{equation}
Equivalently, under the normalized measure, $Q=\eta^{-1/2}$ has
density
\begin{equation}
 f_Q(q)=q+(1-2q^2)\frac{\arccos q}{\sqrt{1-q^2}},
 \qquad 0<q<1.
 \label{eq:sa-path-inverse-root-law}
\end{equation}
\end{theorem}

\begin{proof}
Use $b=s$, $a=s\sinh^2u$, $c=s\sinh^2v$.  The volume Jacobian is
$s^2\sinh(2u)\sinh(2v)$.  The scale integral in $s$ gives
$\Gamma(M)[\lambda_1\sinh^2u+\lambda_2+
\lambda_3\sinh^2v]^{-M}$.  Then put $w=u+v$ and
$t=\cosh^2w$, so $dw=dt/(2\sqrt{t(t-1)})$.  This proves
\eqref{eq:sa-path-one-dimensional}; endpoint integrability follows
from the powers $u^{2m_1-1}$ and $(w-u)^{2m_3-1}$.

For $w\downarrow0$, put $u=w\theta$ in that integral.  Uniform Taylor
expansions on $0\leq\theta\leq1$, after factoring the integrable
endpoint powers, give
\[
 \int_0^w\cdots\,du
 \sim\frac{4w^{2m_1+2m_3-1}}{\lambda_2^M}
       \mathrm B(2m_1,2m_3).
\]
Since $w^2\sim t-1$, this proves
\eqref{eq:sa-path-left-asymptotic}.

For the other endpoint write $q=t^{-1/2}$.  With $a,c$ held fixed,
\eqref{eq:sa-path-cross-ratio} is equivalent to
\begin{equation}
 b(q;a,c)=\frac{q^2(a+c)+2q\sqrt{ac}}{1-q^2},\qquad 0<q<1.
 \label{eq:sa-path-b-inverse}
\end{equation}
As $q\downarrow0$, $b/q\to2\sqrt{ac}$ and
$\partial_qb\to2\sqrt{ac}$.  For $q$ in a fixed small interval,
$q\partial_qb\leq Kb$ and $b/q\leq K(a+c)$ for a constant $K$.
After division by $q^{m_2-1}$, the transformed integrand is therefore
dominated by a constant multiple of
\[
 a^{m_1-1}c^{m_3-1}(a+c)^{m_2}e^{-\lambda_1a-\lambda_3c},
\]
which is integrable.  Dominated convergence gives the density in $q$
asymptotic to
\[
 \frac{C_\Gamma2^{m_2}\Gamma(m_1+m_2/2)
                         \Gamma(m_3+m_2/2)}
 {\prod_j\Gamma(m_j)\,
  \lambda_1^{m_1+m_2/2}\lambda_3^{m_3+m_2/2}}
 q^{m_2-1}.
\]
Multiplication by $|dq/dt|=\tfrac12t^{-3/2}$ proves
\eqref{eq:sa-path-right-asymptotic}.

Finally take unit shapes and a common rate in
\eqref{eq:sa-path-one-dimensional}.  Set $s=u-w/2$.  The identities
\[
 1+\sinh^2u+\sinh^2(w-u)=\cosh w\cosh(2s),
\]
\[
 \sinh(2u)\sinh(2(w-u))=t-\cosh^2(2s)
\]
reduce the integral to
\[
 \lambda^{-3}t^{-3/2}
 \left(t\int_0^w\operatorname{sech}^3x\,dx
             -\int_0^w\operatorname{sech}x\,dx\right).
\]
Using
\[
 \int_0^w\operatorname{sech}x\,dx=\arctan(\sinh w),
\]
\[
 \int_0^w\operatorname{sech}^3x\,dx
 =\tfrac12\bigl(\operatorname{sech}w\tanh w
                         +\arctan(\sinh w)\bigr)
\]
gives \eqref{eq:sa-path-closed-form}.  The change $q=t^{-1/2}$ gives
\eqref{eq:sa-path-inverse-root-law}.  The normalization follows either
by integration or directly from \eqref{eq:sa-total-mass}.
\end{proof}

\section{Period coordinates on maximal cells}
\label{sec:sa-period-system}

The four-simple-zero period system extends to every maximal planar
Strebel cell.  This extension also determines the rank of the forgetful
map at every interior point of such a cell.

Fix $n\geq4$, put $g=n-3$, and use labelled punctures
\[
 z_1=0,\qquad z_2=1,\qquad
 z_3,\ldots,z_{n-1}\in\mathbb C,\qquad z_n=\infty,
\]
with all finite punctures distinct.  Write, with $P$ a polynomial
of degree at most $2n-4$,
\begin{equation}
 D(w)=\prod_{i=1}^{n-1}(w-z_i),\qquad
 q=-\frac1{4\pi^2}\frac{P(w)}{D(w)^2}\,dw^2.
 \label{eq:sa-period-q}
\end{equation}
The prescribed positive perimeters impose the conditions
\begin{equation}
 P(z_i)=p_i^2D'(z_i)^2\quad(1\leq i\leq n-1),
 \qquad [w^{2n-4}]P=p_n^2.
 \label{eq:sa-period-residues}
\end{equation}
There is a convenient explicit choice of reference polynomial:
\begin{equation}
 P_0(w)=p_n^2w^{2n-4}
  +\sum_{i=1}^{n-1}
    \bigl[p_i^2D'(z_i)^2-p_n^2z_i^{2n-4}\bigr]
       \frac{D(w)}{(w-z_i)D'(z_i)}.
 \label{eq:period-reference-polynomial}
\end{equation}
All other polynomials satisfying \eqref{eq:sa-period-residues} are
uniquely parametrized by $g$ complex accessory parameters:
\begin{equation}
 P_{\boldsymbol\kappa}(w)
 =P_0(w)+D(w)\sum_{j=0}^{g-1}\kappa_jw^j,
 \qquad \boldsymbol\kappa\in\mathbb C^g.
 \label{eq:sa-accessory-parameter}
\end{equation}
Indeed, the difference of any two solutions has degree at most $2n-5$
and vanishes at all $n-1$ finite punctures, so division by $D$ leaves
a polynomial of degree at most $n-4=g-1$.

\begin{theorem}[Nondegeneracy of the real period system]
\label{thm:period-general-nondegeneracy}
\label{lem:sa-period-nondegeneracy}
Fix any accessory candidate in \eqref{eq:sa-period-q} satisfying
\eqref{eq:sa-period-residues} whose $2n-4$ zeros are all simple.
No period reality assumption is imposed here.  Its canonical cover
\[
 \widehat\Sigma_{\boldsymbol\kappa}:
       y^2=P_{\boldsymbol\kappa}(w)
\]
has genus $g=n-3$.  Put
\[
 \omega_{\boldsymbol\kappa}
       =\frac{i}{2\pi}\frac{y}{D(w)}\,dw.
\]
Choose cycles disjoint from the poles that represent a positively
oriented symplectic basis
$(\mathfrak a_1,\ldots,\mathfrak a_g,
\mathfrak b_1,\ldots,\mathfrak b_g)$ of the compact cover.  Continue
these cycles in the punctured cover by Gauss--Manin transport in a
simply connected parameter neighbourhood with no zero collisions.
Define column vectors of periods
$\boldsymbol\Pi_{\mathfrak a}$ and
$\boldsymbol\Pi_{\mathfrak b}$ of $\omega_{\boldsymbol\kappa}$, and
define the $g\times g$ matrices
\begin{equation}
 A_{ij}=\oint_{\mathfrak a_i}\frac{w^{j-1}\,dw}{y},\qquad
 B_{ij}=\oint_{\mathfrak b_i}\frac{w^{j-1}\,dw}{y},
 \qquad \tau=BA^{-1}.
 \label{eq:period-matrices-general}
\end{equation}
Writing $\boldsymbol\kappa=\boldsymbol s+i\boldsymbol r$ and ordering
the real variables as $(\boldsymbol s,\boldsymbol r)$, one has
\begin{equation}
 \det
 \frac{\partial(\Im\boldsymbol\Pi_{\mathfrak a},
                 \Im\boldsymbol\Pi_{\mathfrak b})}
      {\partial(\boldsymbol s,\boldsymbol r)}
 =\frac{(-1)^g|\det A|^2\det(\Im\tau)}{(4\pi)^{2g}}
 \ne0.
 \label{eq:sa-period-determinant}
\end{equation}
Thus the imaginary-period map is a local real-analytic diffeomorphism
in the accessory variables at every smooth candidate cover.
\end{theorem}

\begin{proof}
The cover is branched exactly at the $2n-4=2g+2$ simple zeros, so
Riemann--Hurwitz gives genus $g$.  The forms
$w^j\,dw/y$, $0\leq j\leq g-1$, form a basis of holomorphic
one-forms on this hyperelliptic curve.  Differentiation at fixed $w$
gives
\begin{equation}
 \partial_{\kappa_j}\omega_{\boldsymbol\kappa}
       =\frac{i}{4\pi}\frac{w^j\,dw}{y}.
 \label{eq:period-accessory-derivative}
\end{equation}
Thus the real period Jacobian is
\begin{equation}
 \frac1{4\pi}
 \begin{pmatrix}
   \Re A&-\Im A\\
   \Re B&-\Im B
 \end{pmatrix}.
 \label{eq:period-real-block-matrix}
\end{equation}
The Riemann bilinear relations imply that $A$ is invertible and
$\tau=BA^{-1}$ is symmetric with positive definite imaginary part.
For example, a holomorphic form with all $\mathfrak a$-periods zero
has zero $L^2$ norm by the bilinear relation, and hence vanishes;
this proves invertibility.  Applying the same relation after
normalizing the $\mathfrak a$-periods proves positivity of $\Im\tau$.

To evaluate the determinant, first apply the real linear change
$\boldsymbol c=A\boldsymbol\kappa$, whose determinant is
$|\det A|^2$.  The remaining real map has matrix
\[
 \begin{pmatrix}I&0\\\Re\tau&-\Im\tau\end{pmatrix},
\]
with determinant $(-1)^g\det(\Im\tau)$.  The factor
$(4\pi)^{-2g}$ proves \eqref{eq:sa-period-determinant}.

\end{proof}

\begin{proposition}[Sufficiency of handle-period reality]
\label{prop:simple-zero-period-sufficiency}
Fix the distinct marked punctures and positive perimeters.  Among
candidates \eqref{eq:sa-period-q}--\eqref{eq:sa-accessory-parameter}
with $2n-4$ distinct zeros, the conditions
\begin{equation}
 \Im\boldsymbol\Pi_{\mathfrak a}
 =\Im\boldsymbol\Pi_{\mathfrak b}=0
 \label{eq:simple-zero-period-reality}
\end{equation}
are equivalent to being the Strebel differential for these decorated
data.  This equivalence holds for any symplectic basis represented
away from the poles.  In particular, there is at most one accessory
vector in the entire distinct-zero locus satisfying these conditions;
such a vector exists precisely when the Strebel differential has
only simple zeros.
\end{proposition}

\begin{proof}
The residue constraints give quadratic residues
$-p_i^2/(4\pi^2)$ for $q$ and residues $\pm i p_i/(2\pi)$
for $\omega_{\boldsymbol\kappa}$ at the two lifts of each pole.
Consequently every small pole-loop period is real.  The handle
cycles together with these pole loops generate the first homology
of the punctured canonical cover.  Under
\eqref{eq:simple-zero-period-reality}, every closed period of
$\omega_{\boldsymbol\kappa}$ is therefore real.  Changing the
representatives of the handle cycles by pole loops changes their
periods by real numbers and hence leaves the reality condition
unchanged.

There are no additional independent relative reality conditions
in this stratum.  Indeed, let $\mu$ be the deck involution and let
$\gamma$ be any path between lifted zeros, avoiding the poles.
Both endpoints are branch points fixed by $\mu$, so
$\gamma-\mu\gamma$ is a closed cycle.  Since
$\mu^*\omega_{\boldsymbol\kappa}=-\omega_{\boldsymbol\kappa}$,
\[
 2\int_\gamma\omega_{\boldsymbol\kappa}
 =\oint_{\gamma-\mu\gamma}\omega_{\boldsymbol\kappa}
 \in\mathbb R.
\]
In particular all anti-invariant homological coordinates are real.
The real-period characterization of Jenkins--Strebel differentials
in \cite[Definition 2.1, with the homology convention (1.12)--(1.13)]
{BertolaKorotkin} now identifies $q$ as the Strebel differential.
Conversely, for any closed cycle $c$ one has
$\int_c\omega=\tfrac12\int_{c-\mu c}\omega$, and $c-\mu c$ is
anti-invariant.  The characterization therefore implies
\eqref{eq:simple-zero-period-reality} for every Strebel differential
with simple zeros.  Strebel uniqueness for the fixed marked surface
and positive perimeters proves the global uniqueness assertion.
Existence in the distinct-zero locus is exactly the stated condition
on the unique Strebel differential.
\end{proof}

The simple-zero restriction in Proposition~
\ref{prop:simple-zero-period-sufficiency} ensures that all lifted
zeros are fixed by the deck involution.  At even-order zeros the
two distinct lifts contribute relative periods, so this proof does
not eliminate their additional reality conditions.  The proposition
identifies the global differential without selecting its ribbon
type.  To work in a specified maximal cell, choose its transported
critical-edge chart and impose positivity of all signed edge periods
$\ell_e=\int_{\gamma_e}\omega$; these inequalities specify the
positive chamber of that chart.

\begin{corollary}[Local analytic Strebel section]
\label{cor:simple-zero-analytic-section}
At every decorated sphere whose Strebel differential has only simple
zeros, its accessory parameters depend real-analytically on the
marked punctures and positive perimeters in a neighbourhood.
\end{corollary}

\begin{proof}
Transport the cycles in a simply connected parameter neighbourhood
and apply the real-analytic implicit-function theorem to
\eqref{eq:simple-zero-period-reality}, using the nonzero determinant
\eqref{eq:sa-period-determinant}.  This gives a unique local analytic
accessory vector as the decorated data vary.  Shrinking the
neighbourhood keeps all zeros distinct.  Proposition~
\ref{prop:simple-zero-period-sufficiency} then identifies every
member of this local family with the Strebel differential for its
data.  No continuation through the zero-collision locus is used.
\end{proof}

For $n=4$, $g=1$, $z_3=\eta$, and $D(w)=w(w-1)(w-\eta)$.
Formula \eqref{eq:period-reference-polynomial} is the unique reference
quartic with the required values and leading coefficient and with
zero cubic coefficient.  The general determinant reduces to
\[
 \det\frac{\partial(\Im\Pi_{\mathfrak a},\Im\Pi_{\mathfrak b})}
                {\partial(\Re\kappa,\Im\kappa)}
       =-\frac{|A|^2\Im\tau}{16\pi^2}.
\]

\begin{corollary}[Everywhere full rank on maximal cells]
\label{cor:maximal-cell-submersion}
Let $G$ be a reduced planar skeleton on $n\geq4$ individually labelled
vertices with $E=3n-6$ edges.  Its inverse Strebel map is a
real-analytic diffeomorphism from the positive edge-length cone onto
an open domain
\[
 \mathcal D_G\subset\mathcal M_{0,n}\times(0,\infty)^n.
\]
The forgetful map $f_G$ has rank $2n-6$ at every point.  In particular,
both four-point six-edge types $K$ and $M$ have rank two everywhere.
\end{corollary}

\begin{proof}
Maximality implies that every face of $G$ is triangular, so every
zero of the Strebel differential is simple.  Its critical graph is
therefore trivalent.  The metric ribbon-graph correspondence identifies
the positive length cone with its decorated cell, and label-preserving
automorphisms are trivial by Proposition~\ref{prop:comb-exact-weight}.
Since both spaces have real dimension $E=3n-6$, invariance of domain
shows that $\mathcal D_G$ is open.

Corollary~\ref{cor:simple-zero-analytic-section} gives a real-analytic
differential over this decorated domain.  Label its simple zeros and
transport the selected critical-edge paths locally.  The length of
each edge is its signed period, which is real analytic on these data.
This gives a real-analytic inverse to $\mathfrak S_G$.  The latter is
real analytic by Lemma~\ref{lem:cellwise-analyticity}; hence it is a
real-analytic diffeomorphism.  The projection from the open domain
$\mathcal D_G$ to $\mathcal M_{0,n}$ is a submersion, proving the rank
assertion.  The case $n=3$ has a zero-dimensional undecorated target
and satisfies the analogous assertion trivially.
\end{proof}

The accessory derivatives are computable from
\eqref{eq:period-real-block-matrix}.  For a real base coordinate $v$,
differentiate the period reality conditions and solve the resulting
$2g\times2g$ linear system for
$(\partial_v\Re\boldsymbol\kappa,
  \partial_v\Im\boldsymbol\kappa)$.
Differentiate the edge periods on the same transported branches;
their endpoint terms vanish at the zeros.  This determines the
everywhere nonsingular length Jacobian within the selected maximal
cell.

\begin{corollary}[A perimeter-simplex formula for maximal-cell densities]
\label{cor:maximal-cell-simplex-density}
Use real coordinates $z=(z^{(1)},\ldots,z^{(d)})$ on
$\mathcal M_{0,n}$, where $d=2n-6$, and let
\[
 \Delta_{n-1}^{\circ}
   =\{u\in(0,\infty)^n:\textstyle\sum_i u_i=1\}.
\]
For a maximal cell $G$ define its selected perimeter domain
\[
 \mathcal U_G(z)=
 \{u\in\Delta_{n-1}^{\circ}:(z,2u)\in\mathcal D_G\},
 \qquad
 L(z,u)=\mathfrak S_G^{-1}(z,2u).
\]
Then $L_e>0$ and $\sum_eL_e=1$.  Eliminate
$u_n=1-\sum_{i=1}^{n-1}u_i$ and set
\begin{equation}
 \mathcal J_G(z,u)=
 \left|\det\left[
 L,\partial_{z^{(1)}}L,\ldots,\partial_{z^{(d)}}L,
   \partial_{u_1}L,\ldots,\partial_{u_{n-1}}L
 \right]\right|>0.
 \label{eq:maximal-simplex-jacobian}
\end{equation}
For the general source
$C\prod_e\ell_e^{m_e-1}e^{-\lambda_e\ell_e}d\ell_e/\Gamma(m_e)$,
with all shapes and rates positive and $M=\sum_em_e$, an
almost-everywhere version of its undecorated density is
\begin{equation}
 h_G(z)=\frac{C\Gamma(M)}{\prod_e\Gamma(m_e)}
  \int_{\mathcal U_G(z)}
   \frac{\mathcal J_G(z,u)\prod_eL_e(z,u)^{m_e-1}}
        {\left(\sum_e\lambda_eL_e(z,u)\right)^M}
       \,du_1\cdots du_{n-1}.
 \label{eq:maximal-simplex-density}
\end{equation}
Thus the four-point maximal-cell marginal is a three-dimensional
integral with a Jacobian obtained by the period differentiation above.
\end{corollary}

\begin{proof}
Every positive length vector has unique coordinates
\[
 r=\sum_e\ell_e=\frac12\sum_ip_i,\qquad
 u_i=\frac{p_i}{2r},\qquad z=f_G(\ell).
\]
Homogeneity of the Strebel construction gives
$\ell=rL(z,u)$.  Corollary~\ref{cor:maximal-cell-submersion} shows
that this is a real-analytic change of coordinates.  Its Jacobian is
\[
 d^E\ell=r^{E-1}\mathcal J_G(z,u)\,dr\,d^dz\,d^{n-1}u,
\]
because all columns except the scale column carry one factor of $r$.
It is nonzero everywhere, which proves positivity in
\eqref{eq:maximal-simplex-jacobian}.  Substituting the source density
leaves the radial integral
\[
 \int_0^\infty r^{M-1}
  \exp\left(-r\sum_e\lambda_eL_e(z,u)\right)dr
 =\frac{\Gamma(M)}{(\sum_e\lambda_eL_e(z,u))^M}.
\]
Tonelli's theorem gives \eqref{eq:maximal-simplex-density}; finite
total source mass makes this density finite almost everywhere.
\end{proof}

Maximal-cell projections have no interior critical points.  Possible
singular behaviour of their marginal densities must therefore be
studied through the boundary or noncompact ends of the perimeter
fibres.  The formula above asserts an almost-everywhere density and
does not impose pointwise boundedness or smoothness at such limits.

\section{Admissible contraction of Schwinger measures}
\label{sec:gamma-contraction}

This section concerns an analytic extension of the edge weights to
positive real shapes.  Varying these shapes is not an assertion about
a fixed integer-charge field-theory correlator.  It provides a precise
way to approximate a lower-dimensional Strebel measure by measures
on incident higher-dimensional cells.

Let $A\subset E(\Gamma)$ be an admissible contraction set as in
Lemma~\ref{lem:rank-inheritance}, and put $B=E\setminus A$ and
$\Gamma_0=\Gamma\setminus A$.  For $e\in A$, fix $a_e>0$ and
$\lambda_e>0$, and let
\[
 X_e^{(\varepsilon)}\sim
 \operatorname{Gamma}(\varepsilon a_e,\lambda_e)
\]
be independent, with the second parameter denoting the rate.  Let
$Y=(Y_e)_{e\in B}$ be independent of these variables and have any
fixed probability law on $(0,\infty)^B$.  Denote the laws of
$\mathfrak S_\Gamma(X^{(\varepsilon)},Y)$ and
$\mathfrak S_{\Gamma_0}(Y)$ by $P_\varepsilon$ and $P_0$.

\begin{theorem}[Contraction and a modulus-of-continuity estimate]
\label{thm:gamma-contraction}
The probability measures $P_\varepsilon$ converge weakly to $P_0$.
The same holds after projection to undecorated moduli space.  The
limit is unchanged if the shapes of the edges in $A$ tend to zero
at different positive rates, or if admissible subsets are contracted
successively in any order.

Let $d$ be any bounded compatible metric on the target.  For a
compact $K\subset(0,\infty)^B$ and $0<\delta<1$, define
\[
 \omega_K(\delta)=
 \sup_{y\in K,\ s\geq0,\ \|s\|_1\leq\delta}
 d\bigl(\mathfrak S_\Gamma(s,y),
        \mathfrak S_{\Gamma_0}(y)\bigr).
\]
Then $\omega_K(\delta)\to0$ as $\delta\downarrow0$, and the
bounded-Lipschitz distance satisfies
\begin{equation}
 d_{\mathrm{BL}}(P_\varepsilon,P_0)
 \leq 2\mathbb P\{Y\notin K\}
       +\omega_K(\delta)
       +\frac{2\varepsilon}{\delta}
          \sum_{e\in A}\frac{a_e}{\lambda_e}.
 \label{eq:contraction-modulus-bound}
\end{equation}
No global Lipschitz or H\"older regularity of the inverse Strebel map
is required for this conclusion.
\end{theorem}

\begin{proof}
The means satisfy
$\mathbb E\|X^{(\varepsilon)}\|_1
 =\varepsilon\sum_{e\in A}a_e/\lambda_e$.
The forest-contraction extension of the Strebel map is continuous
on $[0,1]^A\times K$, hence uniformly continuous there.  Couple the
two target measures by using the same $Y$.  On the event
$Y\in K$ and $\|X^{(\varepsilon)}\|_1\leq\delta$, the difference
of any bounded $1$-Lipschitz test function is at most
$\omega_K(\delta)$.  On its complement it is at most $2$.
Markov's inequality gives \eqref{eq:contraction-modulus-bound}.
First choose $K$ with arbitrarily large $Y$-probability, then choose
$\delta$ small, and finally let $\varepsilon\downarrow0$.
This proves weak convergence.  Projection is continuous, so the
undecorated statement follows as well.

For unequal vanishing shapes, replace the mean above by
$\sum_{e\in A}\alpha_e/\lambda_e$, which still tends to zero.
Contracting a forest is independent of the order of its edges, and
the product law has the unique limiting law
$\delta_0^{\otimes A}\otimes\operatorname{Law}(Y)$.
This proves order independence for both simultaneous and iterated
limits.
\end{proof}

\begin{proposition}[A conditional quantitative refinement]
\label{prop:gamma-holder-rate}
On a compact set $K$ of surviving lengths, suppose that a bounded
test function $\varphi$ has pullback
$F(s,y)=\varphi(\mathfrak S_\Gamma(s,y))$ satisfying
\[
 |F(s,y)-F(0,y)|\leq L_K\|s\|_1^\theta,
 \qquad \|s\|_1\leq1,\quad y\in K,
 \qquad 0<\theta\leq1.
\]
Then the contribution with $Y\in K$ to
$\int\varphi\,d(P_\varepsilon-P_0)$ is $O_K(\varepsilon)$.
An explicit bound is
\begin{align}
 &\mathbb E\bigl[\mathbf1_{\{Y\in K\}}
       |F(X^{(\varepsilon)},Y)-F(0,Y)|\bigr]
 \nonumber\\
 &\quad\leq
 L_K\sum_{e\in A}\lambda_e^{-\theta}
       \frac{\Gamma(\varepsilon a_e+\theta)}
            {\Gamma(\varepsilon a_e)}
 +2\|\varphi\|_\infty\varepsilon
       \sum_{e\in A}\frac{a_e}{\lambda_e}.
 \label{eq:gamma-holder-rate}
\end{align}
The H\"older assumption is stated explicitly; it is not inferred
from cellwise analyticity or from the topological Strebel theorem.
\end{proposition}

\begin{proof}
On $\|X\|_1\leq1$, use
$(\sum_eX_e)^\theta\leq\sum_eX_e^\theta$ and the exact gamma
moment.  On the complementary event, use Markov's inequality and
boundedness.  Finally,
\[
 \frac{\Gamma(\varepsilon a+\theta)}{\Gamma(\varepsilon a)}
   =\varepsilon a\Gamma(\theta)+O(\varepsilon^2),
\]
which gives the claimed rate.  In particular, a fractional-power
modulus at a wall need not reduce the linear rate of this
gamma-shape approximation.
\end{proof}

\begin{remark}
For the unnormalized Schwinger factors
$\ell^{\alpha-1}e^{-\lambda\ell}d\ell/\Gamma(\alpha)$,
the mass equals $\lambda^{-\alpha}$ and tends to $1$ as
$\alpha\downarrow0$.  Multiplying the probability statements by
these explicitly convergent masses gives the corresponding finite
measure limits.  The theorem concerns admissible contractions inside
decorated moduli space.  It does not identify such a contraction with
a Deligne--Mumford nodal degeneration or with physical OPE sewing.
\end{remark}

\subsection{First variation and total variation distance}

\begin{proposition}[First variation at an admissible contraction]
\label{prop:gamma-first-variation}
Retain the independent variables
$X_e^{(\varepsilon)}\sim\operatorname{Gamma}(\varepsilon a_e,\lambda_e)$
for $e\in A$.  Suppose that the law of $Y$ is supported on a compact
set $K\subset(0,\infty)^B$.  Let
$F:[0,\infty)^A\times K\to\mathbb R$ be bounded and continuous,
and assume that for some $L<\infty$ and $0<\theta\leq1$,
\begin{equation}
 |F(s,y)-F(0,y)|\leq L\|s\|_1^\theta,
 \qquad \|s\|_1\leq1,\quad y\in K.
 \label{eq:gamma-first-variation-holder}
\end{equation}
Writing $\mathbf e_e$ for the $e$th coordinate vector, one has the
expansion
\begin{equation}
 \begin{split}
 \mathbb E F(X^{(\varepsilon)},Y)
 ={}&\mathbb E F(0,Y)\\
 &+\varepsilon\sum_{e\in A}a_e
  \mathbb E\!\left[
    \int_0^\infty
      \bigl(F(t\mathbf e_e,Y)-F(0,Y)\bigr)
         \frac{e^{-\lambda_et}}{t}\,dt
  \right]+o(\varepsilon).
 \end{split}
 \label{eq:gamma-exact-first-variation}
\end{equation}
Every integral on the right is absolutely convergent.  For a law of
$Y$ with noncompact support, the same expansion holds after inserting
$\mathbf1_{\{Y\in K\}}$ in each expectation, provided the stated
hypotheses hold on $K$.
\end{proposition}

\begin{proof}
The assertion is immediate when $A$ is empty.  Otherwise, let
$q=|A|$ and fix $0<\delta<1/q$.
Set $F_0(y)=F(0,y)$.  Divide the source space into the events that
zero, exactly one, or at least two coordinates of
$X^{(\varepsilon)}$ exceed $\delta$.

On the event that all coordinates are at most $\delta$, the norm is
at most one.  By \eqref{eq:gamma-first-variation-holder} and
$(\sum_es_e)^\theta\leq\sum_es_e^\theta$, its contribution in
absolute value is at most
\[
 L\sum_{e\in A}
  \frac{\lambda_e^{\varepsilon a_e}}{\Gamma(\varepsilon a_e)}
   \int_0^\delta
       t^{\varepsilon a_e+\theta-1}e^{-\lambda_et}\,dt.
\]
Since
$\lambda_e^{\varepsilon a_e}/\Gamma(\varepsilon a_e)
=\varepsilon a_e+O(\varepsilon^2)$, this is bounded by
$C\varepsilon\delta^\theta$ for all sufficiently small
$\varepsilon$, with $C$ independent of $\delta$.

For fixed $\delta$, each tail probability
$\mathbb P\{X_e^{(\varepsilon)}>\delta\}$ is $O_\delta(\varepsilon)$.
Independence and a union bound therefore show that the contribution
from at least two coordinates above $\delta$ is
$O_\delta(\varepsilon^2)$.

On the event where exactly coordinate $e$ exceeds $\delta$, integrate
first in that coordinate.  On $[\delta,\infty)$ its density divided
by $\varepsilon$ converges to
\[
 a_e\frac{e^{-\lambda_et}}{t}
\]
and is dominated by an integrable function independent of small
$\varepsilon$.  The remaining coordinates converge to zero in
probability.  Boundedness and continuity of $F$, uniformly on
$[0,\delta]^{A\setminus\{e\}}\times K$ for each fixed $t$, imply
that their integral restricted to this event converges to
$F(t\mathbf e_e,y)-F_0(y)$.  Dominated convergence in $t$ and $y$
therefore gives the limit
\[
 a_e\mathbb E\!\left[
   \int_\delta^\infty
    \bigl(F(t\mathbf e_e,Y)-F_0(Y)\bigr)
       \frac{e^{-\lambda_et}}{t}\,dt\right]
\]
after division by $\varepsilon$.

The omitted interval $(0,\delta)$ in this integral has absolute
value at most $a_eL\delta^\theta/\theta$ by the H\"older condition.
The integral from one to infinity converges by boundedness and
exponential decay.  Letting first $\varepsilon\downarrow0$ and then
$\delta\downarrow0$ proves \eqref{eq:gamma-exact-first-variation}.
The same proof applies to the finite restricted law
$\mathbf1_K\operatorname{Law}(Y)$, proving the last assertion.
\end{proof}

For the geometric application, take
$F(s,y)=\varphi(\mathfrak S_\Gamma(s,y))$ with bounded continuous
$\varphi$.  The admissible forest extension gives continuity on the
partial contraction faces; the H\"older estimate
\eqref{eq:gamma-first-variation-holder} is an additional condition
on this pullback.  The first-order coefficient is a sum of integrals
over faces where exactly one of the contracted edges has positive
length.  Excursions with two positive macroscopic contracted lengths
contribute only at higher order in this limit.

For the unnormalized Schwinger factors
$s_e^{\varepsilon a_e-1}e^{-\lambda_es_e}\,ds_e/
\Gamma(\varepsilon a_e)$, the mass factor is
\[
 \prod_{e\in A}\lambda_e^{-\varepsilon a_e}
 =1-\varepsilon\sum_{e\in A}a_e\log\lambda_e
       +O(\varepsilon^2).
\]
Consequently their first variation is the coefficient in
\eqref{eq:gamma-exact-first-variation} minus
$\bigl(\sum_ea_e\log\lambda_e\bigr)\mathbb E F(0,Y)$.

\begin{corollary}[Total variation at a change of Lebesgue type]
\label{cor:contraction-total-variation}
In the admissible-contraction setting of
Theorem~\ref{thm:gamma-contraction}, suppose $n=4$,
the parent skeleton has rank two almost everywhere,
and the contracted skeleton is a path or a four-cycle.  Give the
surviving lengths a fixed product of positive-shape gamma laws,
independent of the vanishing-shape variables.  Let
$Q_\varepsilon$ and $Q_0$ be the projected probability measures.
Then $Q_\varepsilon\Rightarrow Q_0$, but for every $\varepsilon>0$,
\begin{equation}
 d_{\mathrm{TV}}(Q_\varepsilon,Q_0)
 :=\sup_{B}|Q_\varepsilon(B)-Q_0(B)|=1.
 \label{eq:contraction-total-variation}
\end{equation}
\end{corollary}

\begin{proof}
Weak convergence follows from Theorem~\ref{thm:gamma-contraction}.
For every positive $\varepsilon$, all source shapes are positive,
so Theorem~\ref{thm:four-point-projection-rank} makes
$Q_\varepsilon$ absolutely continuous with respect to area measure.
The probability measure $Q_0$ is supported on the real cross-ratio
locus.  That locus consequently has $Q_\varepsilon$-mass zero
and $Q_0$-mass one, proving the stated total variation distance.
\end{proof}

For an explicit admissible example, take a tetrahedral $K_4$ cell,
retain the path edges $12,23,34$, and delete $13,14,24$.
If the four dual vertices are labelled by the triangular faces
$f_{123},f_{124},f_{134},f_{234}$, the contracted dual edges form the
tree
\[
 f_{123}\;\overset{13}{\longleftrightarrow}\;f_{134}
 \;\overset{14}{\longleftrightarrow}\;f_{124}
 \;\overset{24}{\longleftrightarrow}\;f_{234}.
\]
The surviving field skeleton is connected and reduced, as required.
The first variation in Proposition~\ref{prop:gamma-first-variation}
is a compensated functional on the stated class of test functions.
The subtraction at the contracted point is essential because
$e^{-\lambda t}dt/t$ has infinite mass at zero; a finite signed
Radon derivative is not asserted.

For an explicit normalization check, take
$F(s,y)=\exp(-\sum_{e\in A}b_es_e)$ with $b_e\geq0$.
The exact gamma Laplace transform is
\[
 \mathbb EF(X^{(\varepsilon)},Y)
 =\prod_{e\in A}\left(\frac{\lambda_e}{\lambda_e+b_e}\right)^{\varepsilon a_e}.
\]
Its derivative at zero is
$-\sum_ea_e\log(1+b_e/\lambda_e)$, in agreement with
\eqref{eq:gamma-exact-first-variation}, since
\[
 \int_0^\infty(e^{-bt}-1)\frac{e^{-\lambda t}}{t}\,dt
       =-\log(1+b/\lambda).
\]

\section{Scope and further questions}
\label{sec:discussion}

The four-point classification determines the generic projection rank
and Lebesgue type of every reduced normal-ordered skeleton.  Positive
integer degree equations and a finite list of path and cycle weights
determine the entire singular mass.  Its densities are explicit after
perimeter integration, and the square density remains finite and smooth
for every positive real shape.  At equal degrees the sharp mass bound,
its stability remainder, and the two large-degree regimes quantify
distinct aspects of the decomposition.  In particular, the decreasing
lower bound $3/(k+1)$ does not imply vanishing singular fraction at fixed
unequal channel ratios.

For arbitrary $n$, every maximal cell has projection rank $2n-6$
at every interior point.  For the lower-dimensional cells with $n\geq5$,
the bound $\operatorname{rank}df_G\leq E-1$ and the inheritance principle
remain available, while a complete graph-theoretic rank criterion
requires further work.  One approach is to identify spanning subgraphs of rank $2n-6$ and
apply the inheritance principle.  The four-point comparison between the star and path shows why zero
multiplicities and incidence ranks alone cannot supply such a criterion.

For the four-point maximal sectors, the period construction reduces
the marginal to a three-dimensional integral over normalized perimeters.
The forgetful projection has no interior critical points.  Uniform
estimates for the tetrahedral density must instead control the boundaries
of this perimeter domain, including vanishing critical lengths and
vanishing perimeters.  The square and path formulas supply explicit
models for some of these limits; a complete pointwise analysis of the
maximal-cell marginal remains to be established.

The contraction first variation gives a precise coefficient on bounded
continuous test functions whose pullbacks satisfy a stated local
H\"older estimate.  Establishing such estimates uniformly for specified
families of degenerating metric graphs would extend its geometric
applications.  The total variation obstruction shows why weak
convergence and the compensated test-function expansion are the
appropriate conclusions when the support dimension changes.

Admissible forest contractions preserve a smooth marked sphere and
merge critical vertices.  Deligne--Mumford degenerations instead
involve nodal curves and additional scaling data.  Establishing
factorization at those boundaries would require a separate analysis
of plumbing coordinates, the induced measure, and the relation to
spacetime OPE limits.  Likewise, permutation covariance of the measure
and its positive finite mass do not supply a local worldsheet operator
algebra.  Determining such an algebra remains a distinct part of the
string-reconstruction programme.

The computational supplement contains the enumeration and numerical
checks described in Appendix~\ref{sec:verification}.  Direct unreduced Wick enumeration checks the complete
propagator monomials independently of the skeleton reduction, and a
separate ribbon-permutation check verifies the real-locus symmetry
classification.  The geometric, analytic, and asymptotic results are
proved in the text.

\appendix

\section{Charge conditions and multiplicity polytopes}
\label{subsec:comb-charge-conditions}

For each labelled skeleton, the complete charge condition is the positive
integer system $B_Gm=J$.  We give all its solutions for the representatives
in \eqref{eq:comb-type-edges}; relabelling the vertices relabels the
conditions.  Every parameter and every displayed edge multiplicity in
the following formulas is required to be an integer.

\begin{proposition}[Incidence rank]
\label{prop:comb-incidence-rank}
For a connected loopless graph with $n$ vertices,
\begin{equation}
 \operatorname{rank}_{\mathbb R}B_G=
 \begin{cases}
  n-1,&G\text{ is bipartite},\\
  n,&G\text{ is non-bipartite}.
 \end{cases}
 \label{eq:comb-incidence-rank}
\end{equation}
For a bipartition $V=A\sqcup B$, its only real linear compatibility
condition is
\begin{equation}
 \sum_{i\in A}J_i=\sum_{i\in B}J_i.
 \label{eq:comb-bipartite-charge}
\end{equation}
Whenever the fibre $B_Gm=J$, $m>0$, is nonempty, its real dimension is
$E-\operatorname{rank}B_G$.
\end{proposition}

\begin{proof}
A vector $a$ lies in the left kernel exactly when $a_i+a_j=0$ on every
edge.  Connectedness determines all its entries from one of them.
An odd cycle forces that entry to vanish; otherwise the two bipartition
classes carry opposite constant values.  This proves the rank and
compatibility statements.  A nonempty positive fibre is relatively open
in the corresponding affine solution space, so has its full dimension.
\end{proof}

For later use, define the integer interval
\begin{equation}
 I(v;J):=
 \left[
  \max\{1,J_1-v-J_4+1\},\,
  \min\{J_3-1,J_1-v-1\}
 \right]\cap\mathbb Z.
 \label{eq:comb-interval-I}
\end{equation}
An interval with lower endpoint larger than its upper endpoint is empty.

\paragraph{Trees.}
For $S$, the solution is unique:
\begin{equation}
 (m_{12},m_{13},m_{14})=(J_2,J_3,J_4),
 \qquad J_1=J_2+J_3+J_4.
 \label{eq:comb-charges-S}
\end{equation}
For $P$, the solution is likewise unique when it exists:
\begin{equation}
 (m_{12},m_{23},m_{34})=(J_1,J_2-J_1,J_4),
 \quad
 J_1+J_3=J_2+J_4,
 \quad J_2>J_1.
 \label{eq:comb-charges-P}
\end{equation}

\paragraph{The four-cycle.}
For $C$, solutions exist only if $J_1+J_3=J_2+J_4$, and all of them are
\begin{equation}
 (m_{12},m_{23},m_{34},m_{14})
 =(t,J_2-t,J_3-J_2+t,J_1-t),
 \label{eq:comb-charges-C}
\end{equation}
with
\begin{equation}
 \max\{1,J_2-J_3+1\}\leq t
 \leq\min\{J_1-1,J_2-1\}.
 \label{eq:comb-charges-C-interval}
\end{equation}

\paragraph{A triangle with a pendant edge.}
For $T$, put $r=J_1-J_4$.  The unique possible solution is
\begin{equation}
 m_{12}=\frac{r+J_2-J_3}{2},\quad
 m_{13}=\frac{r+J_3-J_2}{2},\quad
 m_{23}=\frac{J_2+J_3-r}{2},\quad m_{14}=J_4.
 \label{eq:comb-charges-T}
\end{equation}
It exists precisely when the first three displayed quantities are
positive integers.

\paragraph{The two double-edge types with pendant edges.}
For $D_s$, the necessary and sufficient conditions are
$J_1=J_2+J_3+J_4$ and $J_2\geq2$.  The solutions are
\begin{equation}
 (m_{12_a},m_{12_b},m_{13},m_{14})
 =(t,J_2-t,J_3,J_4),\qquad 1\leq t\leq J_2-1.
 \label{eq:comb-charges-Ds}
\end{equation}
For $D_o$, put $v=J_1-J_3$.  The conditions are
$v=J_2-J_4\geq2$, and the solutions are
\begin{equation}
 (m_{12_a},m_{12_b},m_{13},m_{24})
 =(t,v-t,J_3,J_4),\qquad1\leq t\leq v-1.
 \label{eq:comb-charges-Do}
\end{equation}
The two parallel edges are distinct edges of the ribbon skeleton, so
different values of $t$ are not identified by an additional edge swap.

\paragraph{Five edges.}
For $H$, put
\begin{equation}
 v=\frac{J_1+J_2-J_3-J_4}{2}.
 \label{eq:comb-hub-parameter}
\end{equation}
The conditions are $v\in\mathbb Z_{>0}$ and $I(v;J)\ne\varnothing$.
All solutions, with $t\in I(v;J)$, are
\begin{equation}
 \begin{aligned}
 m_{12}&=v,&m_{13}&=t,&m_{23}&=J_3-t,\\
 m_{14}&=J_1-v-t,&m_{24}&=J_4-J_1+v+t.
 \end{aligned}
 \label{eq:comb-charges-H}
\end{equation}
For $L$, put $r=J_1-J_4$ and
\begin{equation}
 v=\frac{r+J_2-J_3}{2},\qquad
 b=\frac{r+J_3-J_2}{2},\qquad
 c=\frac{J_2+J_3-r}{2}.
 \label{eq:comb-charges-L-parameters}
\end{equation}
Solutions exist precisely when $v\geq2$, $b\geq1$, and $c\geq1$ are
integers.  They are
\begin{equation}
 (m_{12_a},m_{12_b},m_{13},m_{23},m_{14})
 =(t,v-t,b,c,J_4),\qquad1\leq t\leq v-1.
 \label{eq:comb-charges-L}
\end{equation}

\paragraph{Six edges.}
For $K$, write $J_{\mathrm{tot}}=J_1+J_2+J_3+J_4$.  A solution exists
if and only if
\begin{equation}
 J_{\mathrm{tot}}\text{ is even},\qquad
 J_i\geq3\ (1\leq i\leq4),\qquad
 2\max_iJ_i\leq J_{\mathrm{tot}}-6.
 \label{eq:comb-charges-K-existence}
\end{equation}
A complete two-parameter description is obtained by setting
\begin{equation}
 d_{12}=\frac{J_1+J_2-J_3-J_4}{2},\quad
 d_{13}=\frac{J_1+J_3-J_2-J_4}{2},\quad
 d_{14}=\frac{J_1+J_4-J_2-J_3}{2}
 \label{eq:comb-K-differences}
\end{equation}
and taking
\begin{equation}
 \begin{aligned}
 m_{12}&=a,&m_{13}&=b,&m_{14}&=J_1-a-b,\\
 m_{34}&=a-d_{12},&m_{24}&=b-d_{13},&
 m_{23}&=J_1-a-b-d_{14},
 \end{aligned}
 \label{eq:comb-charges-K}
\end{equation}
for all integer pairs $(a,b)$ making the six entries positive.

For $M$, use $v$ from \eqref{eq:comb-hub-parameter}.  The conditions are
$v\in\mathbb Z$, $v\geq2$, and $I(v;J)\ne\varnothing$.  The solutions are
\begin{equation}
 \begin{aligned}
 m_{12_a}&=s,&m_{12_b}&=v-s,&m_{13}&=t,\\
 m_{23}&=J_3-t,&m_{14}&=J_1-v-t,&
 m_{24}&=J_4-J_1+v+t,
 \end{aligned}
 \label{eq:comb-charges-M}
\end{equation}
where $1\leq s\leq v-1$ and $t\in I(v;J)$ are independent.  Thus a fixed
oriented cell of type $M$ has exactly $(v-1)|I(v;J)|$ admissible
multiplicity assignments.

All these parameterizations follow by solving the incidence equations.
To verify the extra existence criterion
\eqref{eq:comb-charges-K-existence}, subtract one from every edge
multiplicity of $K_4$.  The remaining degrees are $r_i=J_i-3$.
A nonnegative loopless multigraph with prescribed degrees $r_i$ exists
exactly when $\sum_ir_i$ is even and $2\max_ir_i\leq\sum_ir_i$.
Sufficiency has a short induction: if the total degree is $2q>0$, join
two vertices of largest positive degrees, reduce both degrees by one,
and observe that the new largest degree is at most $q-1$.  Repeat until
the degree sum is zero.  Applying this criterion to the $r_i$ gives
\eqref{eq:comb-charges-K-existence}.

\section{Computational verification}
\label{sec:verification}

\subsection{Independent finite enumeration}
\label{subsec:comb-enumeration}

The standard-library Python program in the computational supplement
\nolinkurl{enumerate_four_point.py} independently enumerates the complete
classification.  For each $3\leq E\leq6$ and each positive composition
$d_1+\cdots+d_4=2E$, it fixes a trace permutation with these cycle lengths
and enumerates all fixed-point-free involutions pairing different vertex
cycles.  It retains precisely the pairings for which the generated
permutation group is transitive, $c(\alpha\beta)=E-2$, and every cycle of
$\alpha\beta$ has length at least three.  Finally it takes the exact
quotient by the product of the four cyclic relabelling groups.

The file \nolinkurl{four_point_skeletons.json} records all $115$ orbit
representatives, including their vertex cycles, pairing transpositions,
face cycles, degree partitions, bipartitions, and stabilizer orders.
It reproduces \eqref{eq:comb-total-cells} and finds stabilizer order one
in every case.  This enumeration verifies the finite classification;
the proof of Theorem~\ref{thm:comb-four-point-classification} does not
depend on the computation.

\subsection{Unreduced Wick contractions and ribbon reflections}

The standard-library script \nolinkurl{check_raw_wick.py} enumerates
normal-ordered Wick pairings without first removing empty digons.
It tests transitivity for connectedness and the permutation Euler
characteristic for genus zero, then records the full monomial in the
six propagators.  Independently, it expands the supplied reduced-cell
list over all positive edge multiplicities compatible with each degree
vector and assigns the weight $\prod_iJ_i$ from
Proposition~\ref{prop:comb-exact-weight}.
For every ordered positive degree vector of even total at most $12$,
these two unreduced integer counts agree monomial by monomial:
$295$ degree vectors, $582$ nonzero propagator monomials, and
$51{,}792$ connected planar labelled pairings.

The same script enumerates all label-preserving edge permutations of
each of the $115$ reduced cells.  In dart notation, a reflection
$\tau$ satisfies $\tau\beta=\beta\tau$ and
$\tau\alpha=\alpha^{-1}\tau$.  It finds exactly one such reflection
for each cell of types $P,C,D_s,D_o,L,M$, and none for
$S,T,H,K$.  In the four types with parallel edges, that reflection
exchanges precisely the two parallel edges.  The program also
rechecks that every label-preserving orientation-preserving
automorphism is the identity.  The counts and explicit dart
permutations are recorded in \nolinkurl{raw_wick_checks.json}.

\subsection{Degree classification and mass polynomials}

The standard-library script \nolinkurl{check_charge_classification.py}
reads the enumerated cells and assigns positive multiplicities directly
to each edge.  It does not call the closed multiplicity formulas in
Appendix~\ref{subsec:comb-charge-conditions}.  With total operator degree
at most $28$, it checks $154{,}427$ cell--multiplicity assignments and
$20{,}475$ ordered positive degree vectors, including odd totals.
The observed classes are $4{,}816$ purely absolutely continuous,
$2{,}183$ mixed, $7$ purely singular, and $13{,}469$ zero.  The seven
purely singular vectors are the six permutations of $(1,1,2,2)$ and
$(2,2,2,2)$.  There are no discrepancies with
Theorem~\ref{thm:charge-lebesgue-classification}.

For $k=2,\ldots,7$, the same direct enumeration recovers the complete
equal-degree mass polynomials, separately for the rank-one and rank-two
types.  A further $190$ checks use exact rational arithmetic to verify
the polynomial identities and sharp inequality for ten positive triples
$(A,B,C)$ and $k=2,\ldots,20$.  The geometric rank classification is
an input to these checks; its analytic proof is not tested by this
finite enumeration.  Results are recorded in
\nolinkurl{charge_classification_checks.json}.

\subsection{Changes of variables and marginal measures}

The script \nolinkurl{check_strebel_measures.py}, using NumPy and SciPy,
checks the square derivative and inverse, the star inverse, and the
path marginal against independent numerical quadrature.  With the
recorded random seed $38271$ and $4{,}000$ square samples, the maximum
square length-reconstruction error is less than $1.2\times10^{-13}$
and the derivative relative error is less than $1.3\times10^{-8}$.
The star inverse error is less than $3.4\times10^{-16}$.
Path quadrature agrees with the unit-shape closed density to within
$1.4\times10^{-16}$ at the tested points, and its numerical total
mass differs from one by less than $10^{-13}$.  General-shape endpoint
coefficients are also evaluated numerically.  The uniform-law sampling
diagnostic gives mean $0.49838$ and variance $0.08227$, compared with
$1/2$ and $1/12$; these sample statistics are checks, not proofs of
the law.  The exact run output is
\nolinkurl{strebel_measure_checks.json}.


\begin{thebibliography}{DGM08}
\raggedright

\bibitem[Aha+07]{AharonyDavidGopakumarKomargodskiRazamat}
O.~Aharony, J.~R.~David, R.~Gopakumar, Z.~Komargodski, and S.~S.~Razamat,
\emph{Remarks on worldsheet theories dual to free large $N$ gauge theories},
Phys. Rev. D \textbf{75} (2007), 106006.
\href{https://doi.org/10.1103/PhysRevD.75.106006}{doi:10.1103/PhysRevD.75.106006}.
\href{https://arxiv.org/abs/hep-th/0703141v2}{arXiv:hep-th/0703141v2}.

\bibitem[AKR06]{AharonyKomargodskiRazamat}
O.~Aharony, Z.~Komargodski, and S.~S.~Razamat,
\emph{On the worldsheet theories of strings dual to free large $N$ gauge theories},
JHEP \textbf{05} (2006), 016.
\href{https://doi.org/10.1088/1126-6708/2006/05/016}{doi:10.1088/1126-6708/2006/05/016}.
\href{https://arxiv.org/abs/hep-th/0602226v2}{arXiv:hep-th/0602226v2}.

\bibitem[BK20]{BertolaKorotkin}
M.~Bertola and D.~Korotkin,
\emph{Hodge and Prym tau functions, Strebel differentials and combinatorial
model of $\mathcal M_{g,n}$},
Commun. Math. Phys. \textbf{378} (2020), 1279--1341.
\href{https://doi.org/10.1007/s00220-020-03819-9}{doi:10.1007/s00220-020-03819-9}.
\href{https://arxiv.org/abs/1804.02495v2}{arXiv:1804.02495v2 [math-ph]}.

\bibitem[DG07]{DavidGopakumar}
J.~R.~David and R.~Gopakumar,
\emph{From spacetime to worldsheet: four point correlators},
JHEP \textbf{01} (2007), 063.
\href{https://doi.org/10.1088/1126-6708/2007/01/063}{doi:10.1088/1126-6708/2007/01/063}.
\href{https://arxiv.org/abs/hep-th/0606078v1}{arXiv:hep-th/0606078v1}.

\bibitem[DGM08]{DavidGopakumarMukhopadhyay}
J.~R.~David, R.~Gopakumar, and A.~Mukhopadhyay,
\emph{Worldsheet properties of extremal correlators in AdS/CFT},
JHEP \textbf{10} (2008), 029.
\href{https://doi.org/10.1088/1126-6708/2008/10/029}{doi:10.1088/1126-6708/2008/10/029}.
\href{https://arxiv.org/abs/0807.5027v1}{arXiv:0807.5027v1 [hep-th]}.

\bibitem[Gop04]{GopakumarII}
R.~Gopakumar,
\emph{From free fields to AdS space. II},
Phys. Rev. D \textbf{70} (2004), 025010.
\href{https://doi.org/10.1103/PhysRevD.70.025010}{doi:10.1103/PhysRevD.70.025010}.
\href{https://arxiv.org/abs/hep-th/0402063v2}{arXiv:hep-th/0402063v2}.

\bibitem[Gop05]{GopakumarIII}
R.~Gopakumar,
\emph{From free fields to AdS. III},
Phys. Rev. D \textbf{72} (2005), 066008.
\href{https://doi.org/10.1103/PhysRevD.72.066008}{doi:10.1103/PhysRevD.72.066008}.
\href{https://arxiv.org/abs/hep-th/0504229v2}{arXiv:hep-th/0504229v2}.

\bibitem[Kon92]{Kontsevich}
M.~Kontsevich,
\emph{Intersection theory on the moduli space of curves and the matrix Airy function},
Commun. Math. Phys. \textbf{147} (1992), 1--23.
\href{https://doi.org/10.1007/BF02099526}{doi:10.1007/BF02099526}.

\bibitem[Str84]{Strebel}
K.~Strebel,
\emph{Quadratic Differentials},
Ergebnisse der Mathematik und ihrer Grenzgebiete, 3.~Folge, vol.~5,
Springer, Berlin, 1984.
\href{https://doi.org/10.1007/978-3-662-02414-0}{doi:10.1007/978-3-662-02414-0}.

\bibitem[Suz19]{Suzuki}
R.~Suzuki,
\emph{Multi-trace correlators from permutations as moduli space},
JHEP \textbf{05} (2019), 168.
\href{https://doi.org/10.1007/JHEP05(2019)168}{doi:10.1007/JHEP05(2019)168}.
\href{https://arxiv.org/abs/1810.09478v3}{arXiv:1810.09478v3 [hep-th]}.

\end{thebibliography}
\end{document}